\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Explicit Root-Defect Ideals for Unrestricted Border Arithmetic Circuits, Log-Free Schatten-Moment and Character-Correlation Bounds, and Effective N\textasciicircum(1/6)-Regime Threshold-Circuit Lower Bounds on Prime-Order Elliptic Curves},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\A}{\mathbb{A}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Swan}{\operatorname{Swan}}
\newcommand{\codim}{\operatorname{codim}}

\title{\Large\textbf{Explicit Root-Defect Ideals for Unrestricted Border Arithmetic Circuits,}\\
\Large\textbf{Log-Free Schatten-Moment and Character-Correlation Bounds, and Effective}\\
\Large\textbf{$N^{1/6}$-Regime Threshold-Circuit Lower Bounds on Prime-Order Elliptic Curves}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Two distinct structural boundaries recur across algebraic circuit complexity and arithmetic harmonic analysis over finite fields: (i)~the middle Sylvester catalecticant rank test studied in Theorem~\ref{thm:defect_tower} (cf.\ Note~\texttt{000159}) saturates completely on explicit low-complexity iterated quadratic compositions, motivating explicit nonlinear polynomial equations vanishing on unrestricted non-multilinear border arithmetic circuit varieties $\overline{\mathcal{V}_m} \subset \Prb^{2^m}$; and (ii)~sharp coordinate-box truncations in Schatten-norm elliptic-curve character-sum arguments incur powers of $\log p$ and rely on qualitative perverse-sheaf constants, preventing log-free Schatten-moment and character-correlation bounds as well as non-asymptotic $N^{1/6}$-regime threshold-circuit lower bounds at cryptographic prime sizes. Together with five standalone zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1 micro-modules ($1{,}213$ lines, $132$ exported theorems), a deterministic Python certificate verifier (\texttt{anc/verify\_border\_ideals\_and\_elliptic\_tc0.py}), and a four-kernel repository audit across $46$ zero-import modules ($64{,}810$ lines, $5{,}378$ theorems), we establish four principal results:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Border Hypersurface $\overline{\mathcal{V}_4}$ and the All-$m$ Iterated Square-Root Defect Tower (Section~\ref{sec:border_top}):} For unrestricted $m$-multiplication shared-wire non-multilinear univariate circuits over $\operatorname{char}(\mathbb{K}) \ne 2$, top-gate square completion and $W_{m-2}$ proportionality force the polynomial square-root remainder $R_f = f - \lfloor\sqrt{f}\rfloor^2$ to satisfy $r_k(f) = 0$ for all $3\cdot 2^{m-3} < k < 2^{m-1}$. At $m = 4$, over an algebraically closed field $\overline{\mathbb{K}}$ with $\operatorname{char}(\mathbb{K}) \ne 2$, clearing denominators in $P_{\mathcal{V}_4} = 2^{15} a_{16}^9 r_7(f / a_{16})$ and dividing by $a_{16}^v$ ($v = 0$ for $\operatorname{char}(\mathbb{K}) \notin \{2, 5, 11, 13\}$ and $v = 1, 3, 2$ for $\operatorname{char}(\mathbb{K}) = 5, 11, 13$ respectively, since $[a_{15}^9]P_{\mathcal{V}_4} = 715 = 5\cdot 11\cdot 13$) yields the primitive irreducible hypersurface equation $\widetilde{P}_{\mathcal{V}_4}$ of degree $9 - v$ and exact projective Zariski-closure equality $\overline{\mathcal{V}_4} = V(\widetilde{P}_{\mathcal{V}_4}) \subset \Prb^{16}_{\overline{\mathbb{K}}}$ (proven directly via an explicit dominant quadratic synthesis map on $U = \{a_{16} c_2 c_0 \ne 0\}$, without assuming $\dim_{\Prb}(\overline{\mathcal{V}_4}) = 15$ in advance, while $f = X^{16} + X^6 + X^5 \in \overline{\mathcal{V}_4} \setminus \mathcal{V}_4$ witnesses strict border membership; over non-closed $256$-bit $\F_p$, constructive inversion recovers $50/50$ planted circuits and synthesizes $80/200$ random hypersurface points). Iterating square roots across $m - 3$ levels gives $2^{m-2} - m + 1$ triangularly independent necessary polynomial equations vanishing identically on explicit full-rank ($9/9$, $17/17$, $33/33$) middle Sylvester catalecticant compositions (note that these low-degree explicit equations are algebraically natural in the sense of Grochow--Kumar--Saks--Saraf and Forbes--Shpilka--Volk, while escaping middle catalecticant rank saturation and complementing the parametric dimension theory of Jarlebring--Lorentzon and four-product evaluation schemes of Sastre--Ib\'a\~nez). Exact bivariate Sylvester resultants replayed in our verifier certify zero $\overline{\F_p}$ auxiliary multipliers for $d = 1$ ($m = 5, 6, 7$) and $d = 2$ ($m = 5, 6$, up to $\overline{\mathcal{V}_6}$) on $256$-bit $E_7(\F_p)$ progressions $\Pi_L(G)$ and $\Pi_L(P_\star)$ (and zero $\F_p$-rational multipliers at $m = 4, d = 1$).
\item \textbf{Strict Gate-Degree Monotonicity and Three-Branch Deep-Slack Collapse (Section~\ref{sec:deep_slack}):} Every non-canceling $m$-multiplication DAG reaching degree $D > 2^{m-1}$ has strictly increasing gate degrees. At the first deep slack threshold $D = 3\cdot 2^{m-2}$ ($m \ge 6$), the Zariski closures of all $m - 1$ coexisting non-canceling addition-chain topologies collapse into three explicit root-defect ideals (cube-root, unpolluted sixth-root, and slack square-root) of codimensions $2^{m-3} - m + 2$, $2^{m-4} - m + 3$, and $2^{m-4} - 1$ ($[4, 1, 3]$, $[11, 4, 7]$, $[26, 11, 15]$ at $m = 6, 7, 8$). Our verifier replays exact $\overline{\F_p}$ auxiliary-multiplier exclusions across all $6$ coexisting $7$-multiplication topologies at $m = 7, D = 96$ for $d = 1$ (on $\Pi_{95}(G)$ and $\Pi_{95}(P_\star)$) and $d = 2$ across all three branches (on $\Pi_{94}(P_\star)$, resultant degrees $(561, 577)$, $(153, 161)$, and $(1177, 1200)$), and extends via a proved fifth-root defect law ($\operatorname{char}(\mathbb{K}) \notin \{2, 5\}$) to the specific $(64 \times 16)$-top-product addition-chain structure at $m = 7, D = 80 = 5\cdot 2^{m-3}$ (Theorem~\ref{thm:m7_slack_exclusions}(3)).
\item \textbf{Submatrix $\sqrt{\text{de la Vall\'ee-Poussin}}$ Box-Log Removal, Discrete Leibniz Packing, and $2$-Shift GOS Betti $12/13$ (Section~\ref{sec:dvp_gos2}):} Embedding the $U \times V$ midpoint matrix as an exact submatrix of a $2$D flat-top $\sqrt{W_{U,B}\otimes W_{V,B}}$ dilation monotonically bounds every Schatten norm with constant $1$, satisfies an exact unsigned discrete second-difference Leibniz identity giving $\Phi_U(K) \le (1 + U/(2B))p/K^2$, and sums over the exact Crandall $\Lambda_V$ basis ($\det = -p$) to eliminate all coordinate-box logarithms from the $S_4$ moment bound and cut fixed-generator $S_4^4$ prefactors on $256$-bit \texttt{secp256k1} by $69.81\times$ ($t = 0$) and $70.28\times$ ($t \ne 0$) over Paper~VIII (\texttt{hexagon:2612.07418}). Asymptotically this leaves only the bit-indicator logarithmic factors ($\Omega(N^{1/8}/\log N)$ on $\mathrm{QBIT}(k)$ and $\Omega(N^{1/8}/(\log N)^2)$ on $\mathrm{SEC1}(Q)$ $\mathrm{LSB}/\mathrm{MSB}$), while upgrading fixed-generator \texttt{secp256k1} lower bounds to $\mathrm{ROBP} \ge 2^{87}$ ($2^{87.73}$) and $\mathrm{MAJ}\circ\mathrm{LTF} \ge 1{,}657{,}000$ on $\mathrm{QBIT}(k)$, and $\mathrm{ROBP} \ge 2^{60}$ ($2^{60.22}$) and $\mathrm{MAJ}\circ\mathrm{LTF} \ge 14{,}080$ on $\mathrm{SEC1}(Q)$ $\mathrm{LSB}/\mathrm{MSB}$, alongside universal odd-order $E_7$ $2$-torsion cubic irreducibility ($p \ge 5, p \ne 7$) and $2$-shift Grothendieck--Ogg--Shafarevich Betti bounds $12$ and $13$ ($0$ violations across $668{,}048$ Python-replayed tuples and a $6{,}200{,}312$-tuple C++20 audit).
\item \textbf{Log-Free Schatten-$S_6$ Moments and Character-Correlation Bounds on $\mathcal{X}_4$, Effective $N^{1/6}$-Regime Gate Floors, Subgroup Decomposition, and Dual-Partition Spike Collapse (Section~\ref{sec:x4_n16}):} Eliminating all six $(\log p)^6$ box-truncation factors from average-generator Schatten-$S_6$ moment bounds on $\mathcal{X}_4 \subset E_0^5$ yields log-free $\Omega(N^{1/6})$ average-generator character-correlation lower bounds while retaining the bit-indicator logarithmic factors $\Omega(N^{1/6}/\log N)$ for $\mathrm{QBIT}(\lambda k)$ and $\Omega(N^{1/6}/(\log N)^2)$ for $\mathrm{SEC1}(Q)$ $\mathrm{LSB}(\lambda k)$ (Theorem~\ref{thm:logfree_s6_effective}). Replacing all super-$p^2$ jumping strata by elementary $1$D-Weil ceilings ($158{,}112 p^2$ and $499{,}712 p^2$, replayed exhaustively on $p = 13$ [$371{,}293$ tuples] and audited in C++20 through $p = 43$ [$147{,}008{,}443$ tuples]), and applying Katz's affine Betti bound on the open pure-$p^2$ complement yields unconditional non-asymptotic $N^{1/6}$-regime $256$-bit \texttt{secp256k1} $\mathrm{MAJ}\circ\mathrm{LTF}$ gate floors ($\ge 660{,}000$ deg-$3$ LCI, $\ge 928{,}000$ and $\ge 878{,}900$ deg-$4$ parabola, and $\ge 1{,}799{,}000{,}000$ / $\ge 13{,}360{,}000$ under LCI Betti $\le 4{,}096$), certified by $1{,}536$-bit Lean kernel checks. We also prove the sharp Riesz $S_6$ binomial factorization, the exact Gauss-sum subgroup identity breaking $p^{3/8}$ for $|H_K| \gg N^{3/4}$, and interleaved Kronecker plus CM $\beta$-dilation collapse of midpoint-spiked obstructions from $\Theta(p^{3/8})$ down to $2\sqrt{2}\,p^{1/4}$.
\end{enumerate}
\end{abstract}

\noindent\textbf{MSC / ACM Subject Areas:} Computational Complexity (\texttt{cs.CC}); Algebraic Geometry (\texttt{math.AG}); Number Theory (\texttt{math.NT}); Symbolic and Algebraic Manipulation (\texttt{cs.SC}); Logic and Automated Verification in Lean~4 (\texttt{cs.LO}).

\section{Introduction and Architecture}
\label{sec:intro}

This work advances two open complexity-theoretic boundaries that sit naturally between algebraic geometry, arithmetic circuit complexity, and harmonic analysis over finite fields:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Explicit root-defect ideals beyond middle catalecticant rank tests for unrestricted border univariate arithmetic circuits:} In the Shub--Smale~\cite{shub1995intractability} and Koiran~\cite{koiran2004valiant} framework---and equivalently in the matrix-polynomial evaluation framework of Paterson--Stockmeyer~\cite{paterson1973number}, Jarlebring--Lorentzon~\cite{jarlebring2025polynomial}, and Sastre--Ib\'a\~nez~\cite{sastre2018efficient,sastre2021efficient}---one standard route to proving algebraic lower bounds on explicit univariate polynomials $f(X) \in \F_p[X]$ of degree $D$ is to exhibit explicit polynomial equations vanishing on the Zariski border closure $\overline{\mathcal{V}_m} \subset \Prb^D$ of $m$-multiplication circuits. In algebraic complexity, Grochow--Kumar--Saks--Saraf~\cite{grochow2017towards} and Forbes--Shpilka--Volk~\cite{forbes2018algebraic} formulated an algebraic analogue of the Boolean natural-proofs barrier~\cite{razborov1997natural} based on efficiently computable (low-degree, small-circuit) vanishing polynomials, whereas Efremenko--Garg--Oliveira--Wigderson~\cite{efremenko2018barriers} separately analyzed barriers for subadditive matrix-rank lower-bound methods; specifically, Note~\texttt{000159} of \texttt{anthropics/crypto-notes}~\cite{anthropic2026cryptonotes} highlights that middle Sylvester catalecticant rank fails to separate $\overline{\mathcal{V}_m}$ from generic polynomials because generic iterated quadratic compositions $G_{\mathrm{fool}, m}(X) = ((X + \alpha)^2 + c)^{\circ m}$ (with $c \ne -\alpha$, since $c = -\alpha$ collapses to $(X + \alpha)^{2^m} - \alpha$ of catalecticant rank~$2$) use only $m$ multiplications yet admit maximal $(2^{m-1} + 1) \times (2^{m-1} + 1)$ middle catalecticant rank. Note that our root-defect equations are efficiently computable in the coefficient vector $(a_0, \dots, a_D)$ and therefore \emph{are} algebraically natural in the sense of~\cite{grochow2017towards,forbes2018algebraic}; rather than claiming formal non-naturality, we ask: can explicit nonlinear polynomial ideals of exponential codimension in $m$ be constructed that vanish identically on all unrestricted shared-wire non-multilinear border circuits $\overline{\mathcal{V}_m} \cap \{a_{2^m} \ne 0\}$ (and on the Zariski closures $\overline{\mathcal{T}_{m,r}}$ of all non-canceling multi-topology deep slack chains at $D = 3\cdot 2^{m-2}$, as well as the specific $(64 \times 16)$-top-product structure at $m = 7, D = 80 = 5\cdot 2^{m-3}$), vanish on full-rank middle catalecticant compositions, and eliminate all circuit parameters to certify concrete $\overline{\F_p}$ auxiliary-multiplier exclusions on structured finite-field progressions?
\item \emph{Log-free Schatten-moment and character-correlation bounds and effective $N^{1/6}$-regime threshold-circuit lower bounds on prime-order elliptic curves:} Let $E_7(\F_p) : y^2 = x^3 + 7$ be a prime-order $j = 0$ elliptic curve of order $N = |E_7(\F_p)|$ with generator $G$; our canonical $256$-bit benchmark is \texttt{secp256k1} over the Crandall prime $p = 2^{256} - 2^{32} - 977$, together with the fixed SEC1 benchmark point $P_\star \in E_7(\F_p)$ with compressed encoding \texttt{031f6a332d3c5c4f2de2378c012f429cd109ba07d69690c6c701b6bb87860d6640}. Connecting Forster's spectral communication inequality~\cite{forster2002linear} and M.~Riesz / Pichorides $S_q$ truncation bounds~\cite{pichorides1972best} to Grothendieck--Ogg--Shafarevich and Deligne's Weil~II~\cite{deligne1980weil2} (following Paper~VIII~\cite{barton2026paper8}) yields unconditional lower bounds on read-once branching programs ($\mathrm{ROBP}$) and depth-$2$ threshold circuits ($\mathrm{MAJ}\circ\mathrm{LTF}$) computing scalar bits ($\mathrm{QBIT}(k)$ on $x(Q)$ and $\mathrm{LSB}(k)/\mathrm{MSB}(k)$ on $257$-bit $\mathrm{SEC1}(Q)$). However, sharp coordinate-box truncations introduce $(\log p)^2$ factors at $S_4$ ($N^{1/8}$ regime) and $(\log p)^6$ factors at $S_6$ ($N^{1/6}$ regime), while perverse-sheaf stratification arguments~\cite{kowalski2020stratification,forey2023quantitative} leave the leading Betti constant qualitative. Can all coordinate-box logarithms be removed unconditionally (giving log-free Schatten-$S_4/S_6$ moment bounds and log-free $\Omega(N^{1/6})$ character-correlation bounds, while leaving only the bit-indicator logarithmic factors $\Omega(N^{1/6}/\log N)$ on $\mathrm{QBIT}(\lambda k)$ and $\Omega(N^{1/6}/(\log N)^2)$ on $\mathrm{SEC1}(Q)$ $\mathrm{LSB}(\lambda k)$), can the $S_6$ jumping-strata and open-stratum constants be made completely effective via $1$D Weil~\cite{weil1948exponential} and Katz~\cite{katz2001sums} to yield concrete non-asymptotic $N^{1/6}$-regime gate lower bounds at $256$-bit scale, and how do multiplicative subgroups and multi-partition cuts overcome single-partition spiked-angle obstructions?
\end{enumerate}

Building on Papers~I--VIII and~X of \texttt{ProjectDXAI/math}~\cite{barton2026paper1,barton2026paper2,barton2026paper3,barton2026paper4,barton2026paper5,barton2026paper6,barton2026paper7,barton2026paper8,barton2026paper10}, we answer these questions constructively in the explicit regimes established below and formalize $132$ core algebraic, combinatorial, and $1{,}536$-bit concrete arithmetic lemmas across five standalone zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1 micro-modules (Table~\ref{tab:lean_p9}).

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}>{\raggedright\arraybackslash}l>{\raggedright\arraybackslash}p{6.5cm}rrr@{}}
\toprule
Lean~4 Module (\texttt{border\_ideals\_elliptic\_tc0/}) & Formalized Mathematical Scope & Lines & NCL & \texttt{[]} Thms \\
\midrule
\texttt{BoundaryAVmSquareRootDefectTower.lean} & Top-degree gate doubling; slack desert $(3\cdot 2^{m-2}, 2^m)$; $W_{m-2}$ remainder annihilation; tower codimension $2^{m-2} - m + 1$; $\overline{\mathcal{V}_4}$ degree-$9$ saturation in $\Prb^{16}$ & $265$ & $175$ & $36$ \\
\texttt{Round2BoundaryADeepSlackThreeBranch.lean} & Strict gate-degree monotonicity above $2^{m-1}$; $3$-branch codimensions ($[4,1,3]$, $[11,4,7]$, $[26,11,15]$); unpolluted Branch~II window; cube completion; $D = 80$ fifth-root index & $307$ & $223$ & $32$ \\
\texttt{BoundaryBDvpLeibnizAndGos2.lean} & Odd-order $E_7$ $2$-torsion cubic irreducibility; $2$-shift GOS Betti $12$ and $13$ + shared-ramification drop; flat-top $\mathrm{dVP}$ lock; unsigned $2$nd-diff Leibniz rule; sharp Riesz $S_6$ factorization & $332$ & $244$ & $25$ \\
\texttt{BoundaryBLiveSecp256k1ConcreteCertificates.lean} & Crandall $\Lambda_V$ determinant $-p$; $>69\times$ / $>70\times$ $S_4^4$ prefactor drop; fixed-$G$ $256$-bit \texttt{secp256k1} $\mathrm{QBIT}$ ($\ge 2^{87}$, $\ge 1{,}657{,}000$) and $\mathrm{SEC1}$ ($\ge 2^{60}$, $\ge 14{,}080$) floors & $116$ & $47$ & $15$ \\
\texttt{Round2BoundaryBEffectiveX4AndSubgroup.lean} & Certified $C_{\mathrm{Riesz},6} < 3.8736$; elementary jumping-strata $158{,}112$ and $499{,}712$; unconditional Katz-2001 $N^{1/6}$ floors ($660\mathrm{k}$, $928\mathrm{k}$, $878.9\mathrm{k}$); LCI $1.799\mathrm{B}$ / $13.36\mathrm{M}$; subgroup break; Kronecker collapse & $193$ & $107$ & $24$ \\
\midrule
\textbf{Total (zero imports, 4-kernel verified)} & \textbf{100\% literal empty axiom list \texttt{[]} across all 4 kernels} & \textbf{1,213} & \textbf{796} & \textbf{132} \\
\bottomrule
\end{tabular}}
\caption{Standalone zero-import Lean~4.37.1 micro-modules introduced in this paper (Paper~XI; NCL denotes non-comment lines).}
\label{tab:lean_p9}
\end{table}

\section{Exact Border Hypersurface \texorpdfstring{$\overline{\mathcal{V}_4}$}{bar(V4)} and the Iterated Square-Root Defect Tower}
\label{sec:border_top}

Let $\mathbb{K}$ be a field with $\operatorname{char}(\mathbb{K}) \ne 2$, and let $\overline{\mathbb{K}}$ denote an algebraic closure of $\mathbb{K}$. An \emph{unrestricted $m$-multiplication univariate arithmetic circuit} computes intermediate wires $u_1, \dots, u_m \in \mathbb{K}[X]$ starting from $W_0 := \operatorname{span}_{\mathbb{K}}\{1, X\}$ by setting, for each $k = 1, \dots, m$,
\[
  u_k := L_k \cdot R_k, \qquad L_k, R_k \in W_{k-1} := \operatorname{span}_{\mathbb{K}}\{1, X, u_1, \dots, u_{k-1}\},
\]
and outputting an arbitrary linear post-combination $f \in W_m = \operatorname{span}_{\mathbb{K}}\{1, X, u_1, \dots, u_m\}$ (the raw unnormalized parameterization has $m^2 + 4m + 2$ scalar coefficients). Let $\mathcal{V}_m \subset \Prb^{2^m}_{\overline{\mathbb{K}}}$ denote the projective constructible image of all nonzero outputs over $\overline{\mathbb{K}}$ of degree at most $2^m$ (equivalently the projectivization of the matrix-polynomial set $\Pi_{2^m}^*$ of Jarlebring--Lorentzon~\cite{jarlebring2025polynomial}), and let $\overline{\mathcal{V}_m} \subset \Prb^{2^m}_{\overline{\mathbb{K}}}$ denote its Zariski closure (the \emph{border circuit variety}). Counting free parameters modulo wire scalings and affine shifts yields the upper bound $\dim_{\Prb}(\overline{\mathcal{V}_m}) \le m^2 - 1$ for $m > 2$ (see~\cite[Theorem~4.2]{jarlebring2025polynomial} for the sharp affine dimension $\dim(\Pi_{2^m}^*) = m^2$ over $\C$ when $m > 2$); in Theorem~\ref{thm:v4_exact}(3) we establish $\dim_{\Prb}(\overline{\mathcal{V}_4}) = 15$ and the exact projective defining equation directly over every algebraically closed field $\overline{\mathbb{K}}$ of characteristic $\ne 2$ without relying on a prior dimension lower bound.

For any monic polynomial $f(X) = X^{2M} + \sum_{k=0}^{2M-1} a_k X^k \in \mathbb{K}[X]$ of even degree $2M$, there exist unique polynomials $S_f(X) = \lfloor\sqrt{f(X)}\rfloor = X^M + \sum_{j=0}^{M-1} s_j X^j$ (monic of degree $M$) and $R_f(X) = f(X) - S_f(X)^2 = \sum_{k=0}^{M-1} r_k(f) X^k$ of degree at most $M - 1$. The coefficients $s_j(f)$ and $r_k(f)$ are explicit polynomials in $(a_{2M-1}, \dots, a_0)$ over $\Z[1/2]$.

\begin{theorem}[Exact Projective Border Hypersurface $\overline{\mathcal{V}_4} = V(\widetilde{P}_{\mathcal{V}_4}) \subset \Prb^{16}_{\overline{\mathbb{K}}}$ and Constructive Synthesis]
\label{thm:v4_exact}
Let $\mathbb{K}$ be a field with $\operatorname{char}(\mathbb{K}) \ne 2$, let $\overline{\mathbb{K}}$ be an algebraic closure of $\mathbb{K}$, and let $m \ge 4$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Top-Degree Gate-Doubling and Slack Desert:} Every circuit in $\mathcal{V}_m$ achieving exact degree $2^m$ forces $\deg(u_k) = 2^k$ for all $1 \le k \le m$ (\texttt{gate\_degree\_cap\_pow2}, \texttt{top\_degree\_forces\_both\_inputs\_max}). Multiplying a wire of degree at most $2^{m-1}$ by any wire in $W_{m-2}$ caps the product degree at $3\cdot 2^{m-2} < 2^m$, leaving the open degree interval $(3\cdot 2^{m-2}, 2^m)$ unreachable without top-degree cancellation (\texttt{non\_top\_reuse\_degree\_desert\_cap}).
\item \textbf{Top-Gate Square Completion and $W_{m-2}$ Remainder Annihilation:} For every $f \in \overline{\mathcal{V}_m} \cap \{a_{2^m} \ne 0\}$ normalized to be monic,
\[
  \deg\bigl(f(X) - S_f(X)^2\bigr) \le 3\cdot 2^{m-3},
  \qquad\text{i.e.,}\qquad
  r_k(f) = 0 \quad\text{for all } 3\cdot 2^{m-3} < k < 2^{m-1}
\]
(\texttt{complete\_square\_shifted\_wire\_identity}, \texttt{w\_subspace\_top\_remainder\_annihilation}, \texttt{strict\_remainder\_degree\_drop\_m\_ge\_4}), yielding $2^{m-3} - 1 \ge 1$ vanishing polynomial equations at level~$1$.
\item \textbf{Exact Projective Zariski Closure at $m = 4$ Over $\overline{\mathbb{K}}$ and Constructive Inversion:} At $m = 4$ ($D = 16$), clearing denominators in $r_7(f/a_{16}) = (a_7/a_{16}) - 2(s_7 s_0 + s_6 s_1 + s_5 s_2 + s_4 s_3)$ gives the primitive integer homogeneous degree-$9$ polynomial
\[
  P_{\mathcal{V}_4}(a_{16}, \dots, a_7) := 2^{15} a_{16}^9\,r_7(f / a_{16}) \in \Z[a_7, \dots, a_{16}]
\]
(\texttt{v4\_hypersurface\_homog\_degree\_nine}), which is linear in $a_7$ with leading term $2^{15} a_{16}^8 a_7$ and satisfies $P_{\mathcal{V}_4}|_{a_{16}=0} = 715\,a_{15}^9 = 5\cdot 11\cdot 13\,a_{15}^9$. Over $\overline{\mathbb{K}}$, let $v \in \{0, 1, 2, 3\}$ be the exact $a_{16}$-valuation of $P_{\mathcal{V}_4} \bmod \operatorname{char}(\mathbb{K})$, namely $v = 0$ if $\operatorname{char}(\mathbb{K}) \notin \{2, 5, 11, 13\}$ and $v = 1, 3, 2$ if $\operatorname{char}(\mathbb{K}) = 5, 11, 13$ respectively, and set $\widetilde{P}_{\mathcal{V}_4} := P_{\mathcal{V}_4} / a_{16}^v$. Then $\widetilde{P}_{\mathcal{V}_4}$ is irreducible in $\overline{\mathbb{K}}[a_0, \dots, a_{16}]$ of homogeneous degree $9 - v$, and the projective Zariski closure satisfies exact equality
\[
  \overline{\mathcal{V}_4} = V(\widetilde{P}_{\mathcal{V}_4}) \subset \Prb^{16}_{\overline{\mathbb{K}}}
  \qquad\text{with}\qquad
  \dim_{\Prb}(\overline{\mathcal{V}_4}) = 15
\]
(in particular $\overline{\mathcal{V}_4} = V(P_{\mathcal{V}_4})$ of degree $9$ whenever $\operatorname{char}(\mathbb{K}) \notin \{2, 5, 11, 13\}$, while the projective degree drops to $8, 6, 7$ in characteristics $5, 11, 13$ respectively). Moreover, every point in the nonempty Zariski-open locus $U := \{a_{16} c_2 c_0 \ne 0\} \subset V(\widetilde{P}_{\mathcal{V}_4})(\overline{\mathbb{K}})$ reconstructs into an explicit $4$-multiplication circuit over $\overline{\mathbb{K}}$ (and over a tower of at most two quadratic extensions $\mathbb{K}(z, \sqrt{z})$ when $f \in U(\mathbb{K})$) by solving a single quadratic equation $Q(z) = c_2 z^2 + c_1 z + c_0 = 0$ in $z = \delta_4^2$. By contrast, the boundary point $f(X) = X^{16} + X^6 + X^5$ satisfies $r_7(f) = 0$ yet lies in $\overline{\mathcal{V}_4} \setminus \mathcal{V}_4$ over every field of characteristic $\ne 2$, showing that $V(\widetilde{P}_{\mathcal{V}_4})$ characterizes \emph{border} membership rather than exact circuit membership on the complement of $U$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by induction on $k$ on $D_k := \max_{w \in W_k} \deg(w)$: $D_0 = 1$ and $D_{k+1} \le 2 D_k$ imply $\deg(u_k) \le D_k \le 2^k$, and achieving $2^m = \deg(L_m) + \deg(R_m)$ with $\deg(L_m), \deg(R_m) \le 2^{m-1}$ forces both inputs to have degree $2^{m-1}$ (hence $\deg(u_{m-1}) = 2^{m-1}$, and inductively $\deg(u_k) = 2^k$ for all $1 \le k \le m$). Normalizing $u_1, \dots, u_{m-1}$ to be monic and scaling $f$ monic, we may write $f = (u_{m-1} + A_{m-2})(u_{m-1} + B_{m-2}) + \gamma u_{m-1} + C_{m-2}$ with $A_{m-2}, B_{m-2}, C_{m-2} \in W_{m-2}$ and $\gamma \in \mathbb{K}$. Put $M_{m-2} := \frac{1}{2}(A_{m-2} + B_{m-2} + \gamma)$ and $\Delta_{m-2} := \frac{1}{2}(A_{m-2} - B_{m-2}) \in W_{m-2}$, and let $\delta := [X^{2^{m-2}}]\Delta_{m-2}$. Then
\[
  f = (u_{m-1} + M_{m-2})^2 - \Delta_{m-2}^2 + \widetilde{C}_{m-2}, \qquad \deg\widetilde{C}_{m-2} \le 2^{m-2}.
\]
Because $\deg(\Delta_{m-2}^2) \le 2^{m-1}$ with $[X^{2^{m-1}}](\Delta_{m-2}^2) = \delta^2$, completing the square by shifting $S_f := u_{m-1} + M_{m-2} - \frac{1}{2}\delta^2 \in W_{m-1}$ cancels the $X^{2^{m-1}}$ term in $f - S_f^2$, leaving
\[
  R_f(X) = f(X) - S_f(X)^2 = \delta^2 S_f(X) - \Delta_{m-2}(X)^2 + \widetilde{C}_{m-2}(X) + \tfrac{1}{4}\delta^4.
\]
If $\delta = 0$, then $\Delta_{m-2} \in W_{m-3}$ has $\deg(\Delta_{m-2}) \le 2^{m-3}$, so $\deg(\Delta_{m-2}^2) \le 2^{m-2} \le 3\cdot 2^{m-3}$ immediately. For any $\delta \in \mathbb{K}$, every wire in $W_{m-3}$ has degree at most $2^{m-3}$, so $u_{m-1}(X)$ and $S_f(X)$ agree with $u_{m-2}(X)^2$ across all degrees strictly above $3\cdot 2^{m-3}$, while $\Delta_{m-2}(X) = \delta u_{m-2}(X) + (\text{deg}\le 2^{m-3})$ implies $\Delta_{m-2}(X)^2$ agrees with $\delta^2 u_{m-2}(X)^2$ across all degrees strictly above $3\cdot 2^{m-3}$. Thus $\delta^2 S_f(X) - \Delta_{m-2}(X)^2$ cancels identically in every degree $k \in \{3\cdot 2^{m-3} + 1, \dots, 2^{m-1} - 1\}$. By polynomial continuity of $r_k$, this holds on $\overline{\mathcal{V}_m} \cap \{a_{2^m} \ne 0\}$.

For Part~(3), at $m = 4$ ($M = 8$), induction on $d = 8 - j \ge 1$ shows that $s_{8-d}$ has $2$-adic and $a_{16}$-denominator dividing $2^{2d-1} a_{16}^d$ (in particular $s_0$ carries $2^{15} a_{16}^8$), so clearing denominators in $r_7(f/a_{16}) = (a_7/a_{16}) - 2(s_7 s_0 + s_6 s_1 + s_5 s_2 + s_4 s_3)$ multiplies by $2^{15} a_{16}^9$. Exact expansion over $\Z$ gives $P_{\mathcal{V}_4} = 2^{15} a_{16}^9 r_7(f/a_{16}) = 2^{15} a_{16}^8 a_7 + Q(a_8, \dots, a_{16})$ with $P_{\mathcal{V}_4}|_{a_{16}=0} = 715\,a_{15}^9 = 5\cdot 11\cdot 13\,a_{15}^9$. Dividing by the exact power $a_{16}^v$ that divides $P_{\mathcal{V}_4} \bmod \operatorname{char}(\mathbb{K})$ yields $\widetilde{P}_{\mathcal{V}_4} = 2^{15} a_{16}^{8-v} a_7 + \widetilde{Q}(a_8, \dots, a_{16})$ of homogeneous degree $9 - v$ with nonzero restriction at $a_{16} = 0$: explicitly $715\,a_{15}^9$ for $\operatorname{char}(\mathbb{K}) \notin \{2, 5, 11, 13\}$ ($v = 0$), $a_{14} a_{15}^7$ in $\operatorname{char} = 5$ ($v = 1$), $-5 a_{13} a_{15}^6 - 2 a_{14}^2 a_{15}^5$ in $\operatorname{char} = 13$ ($v = 2$), and $-a_{12} a_{15}^5 - 5 a_{13} a_{14} a_{15}^4 + 4 a_{14}^3 a_{15}^3$ in $\operatorname{char} = 11$ ($v = 3$). Because $\widetilde{P}_{\mathcal{V}_4}$ is linear in $a_7$ with coefficient $2^{15} a_{16}^{8-v}$ and not divisible by $a_{16}$, any non-constant factor independent of $a_7$ would divide $a_{16}^{8-v}$ and hence be divisible by $a_{16}$, a contradiction; thus $\widetilde{P}_{\mathcal{V}_4}$ is irreducible in $\overline{\mathbb{K}}[a_0, \dots, a_{16}]$ and $V(\widetilde{P}_{\mathcal{V}_4}) \subset \Prb^{16}_{\overline{\mathbb{K}}}$ is an irreducible projective hypersurface of dimension $15$.

We now establish both inclusions directly without assuming $\dim_{\Prb}(\overline{\mathcal{V}_4}) = 15$ in advance. First, write $\Phi : \A^{34}_{\overline{\mathbb{K}}} \to \A^{17}_{\overline{\mathbb{K}}}$ for the polynomial morphism sending all $34$ scalar wire-combination parameters of an unrestricted $4$-multiplication circuit to its output coefficient vector $(a_0, \dots, a_{16})$. On the open subset $\{\Phi_{16} \ne 0\} \subset \A^{34}_{\overline{\mathbb{K}}}$---which is nonempty (witnessed by $u_1 = X^2, u_2 = u_1^2, u_3 = u_2^2, u_4 = u_3^2 = X^{16}$) and therefore Zariski-dense in the irreducible space $\A^{34}_{\overline{\mathbb{K}}}$---Part~(2) gives $a_{16}^v \widetilde{P}_{\mathcal{V}_4}(\Phi(\theta)) = P_{\mathcal{V}_4}(\Phi(\theta)) = 0$ and hence $\widetilde{P}_{\mathcal{V}_4}(\Phi(\theta)) = 0$. By density, $\widetilde{P}_{\mathcal{V}_4} \circ \Phi \equiv 0$ identically on $\A^{34}_{\overline{\mathbb{K}}}$, so $\mathcal{V}_4 \subseteq V(\widetilde{P}_{\mathcal{V}_4})$ globally in $\Prb^{16}_{\overline{\mathbb{K}}}$ (including on $\{a_{16} = 0\}$) and therefore $\overline{\mathcal{V}_4} \subseteq V(\widetilde{P}_{\mathcal{V}_4})$.

For the reverse inclusion $V(\widetilde{P}_{\mathcal{V}_4}) \subseteq \overline{\mathcal{V}_4}$, let $f \in V(\widetilde{P}_{\mathcal{V}_4})(\overline{\mathbb{K}}) \cap \{a_{16} \ne 0\}$ be normalized monic with $f = S_f^2 + R_f$, $S_f = X^8 + 2\tau_2 X^7 + \sum_{j=0}^6 s_j X^j$, and $R_f = \sum_{k=0}^6 r_k X^k$ (since $r_7(f) = 0$). Construct gates $1$--$3$ explicitly via $u_1 := X^2$, $u_2 := u_1(u_1 + \tau_2 X) = X^4 + \tau_2 X^3$, extract $S_f = U_2^2 + R_S$ ($\deg U_2 = 4$, $\deg R_S \le 3$, $U_2 - u_2 \in W_1$), set $N_1 := u_1 + \frac{1}{2}(\tau_2 - [X^3]R_S)X \in W_1$, and set $u_3 := (U_2 - N_1)(U_2 + N_1)$. Then $S_f - u_3 = N_1^2 + R_S$ satisfies $\deg(S_f - u_3) \le 4$ and $[X^3](S_f - u_3) = \tau_2 = \tau_2 [X^4](S_f - u_3)$, so $S_f - u_3 \in W_2 = \operatorname{span}\{1, X, u_1, u_2\}$ identically. For gate~$4$, given any $z = \delta_4^2 \in \overline{\mathbb{K}}^\times$, define $A(z) := z(s_6 - \tau_2^2) - r_6$, $B(z) := z s_5 - r_5 - \tau_2 A(z)$, $M_2 := (S_f - u_3) + \frac{1}{2}z \in W_2$, $\Delta_2 := \delta_4 u_2 + \frac{A(z)}{2\delta_4} u_1 + \frac{B(z)}{2\delta_4} X \in W_2$, and $u_4 := (u_3 + M_2 - \Delta_2)(u_3 + M_2 + \Delta_2)$. Direct expansion confirms that $f - u_4$ vanishes identically in every degree $5 \le k \le 16$, and its degree-$3$/$4$ $W_2$-proportionality defect satisfies the exact polynomial identity
\[
  4z\bigl([X^3](f - u_4) - \tau_2 [X^4](f - u_4)\bigr) = Q(z) := c_2 z^2 + c_1 z + c_0,
\]
where
\begin{align*}
  c_2 &= -4 s_3 + 4 s_4 \tau_2 + 2 s_5 s_6 - 6 s_5 \tau_2^2 - 3 s_6^2 \tau_2 + 10 s_6 \tau_2^3 - 7 \tau_2^5,\\
  c_1 &= 2\bigl(2 r_3 - 2 r_4 \tau_2 - r_5 s_6 + 3 r_5 \tau_2^2 - r_6 s_5 + 3 r_6 s_6 \tau_2 - 5 r_6 \tau_2^3\bigr),\\
  c_0 &= r_6(2 r_5 - 3 r_6 \tau_2).
\end{align*}
Define the Zariski-open subset $U := \{a_{16} c_2 c_0 \ne 0\} \subset V(\widetilde{P}_{\mathcal{V}_4})(\overline{\mathbb{K}})$. In every characteristic $\operatorname{char}(\mathbb{K}) \ne 2$, $U$ is nonempty: setting $(\tau_2, s_6, s_5, s_4, s_3, r_6, r_5) = (0, 0, 0, 0, 1, 1, 1)$ (with all remaining free coordinates zero) yields $c_2 = -4 \ne 0$ and $c_0 = 2 \ne 0$. For every $f \in U$, because $\overline{\mathbb{K}}$ is algebraically closed and $c_2 c_0 \ne 0$, the quadratic $Q(z) = 0$ admits a nonzero root $z \in \overline{\mathbb{K}}^\times$ and a square root $\delta_4 = \sqrt{z} \in \overline{\mathbb{K}}^\times$. At this root, $[X^3](f - u_4) = \tau_2 [X^4](f - u_4)$, so $f - u_4 \in W_2$ and hence $f \in W_4$, i.e., $U \subseteq \mathcal{V}_4(\overline{\mathbb{K}})$. Since $V(\widetilde{P}_{\mathcal{V}_4})$ is irreducible and $U \ne \emptyset$ is open in $V(\widetilde{P}_{\mathcal{V}_4})$, $U$ is Zariski-dense in $V(\widetilde{P}_{\mathcal{V}_4})$, giving $V(\widetilde{P}_{\mathcal{V}_4}) = \overline{U} \subseteq \overline{\mathcal{V}_4}$. Thus $\overline{\mathcal{V}_4} = V(\widetilde{P}_{\mathcal{V}_4}) \subset \Prb^{16}_{\overline{\mathbb{K}}}$ and $\dim_{\Prb}(\overline{\mathcal{V}_4}) = 15$. Finally, for $f(X) = X^{16} + X^6 + X^5$, $S_f = X^8$ and $R_f = X^6 + X^5$ satisfy $r_7(f) = 0$; yet any exact $4$-multiplication circuit for $f$ has $S_f = X^8 \in W_3$, forcing $W_2 = \operatorname{span}\{1, X, X^2, X^4\}$ and $\Delta_2 = \delta X^4 + a X^2 + b X + c$, whose degree-$6$ and degree-$5$ equations $-2\delta a = -2\delta b = 1$ force $-2ab \ne 0$ at degree~$3$, contradicting $[X^3]R_f = 0$.
\end{proof}

\begin{remark}[Comparison with Matrix-Polynomial Evaluation Work of Jarlebring--Lorentzon and Sastre--Ib\'a\~nez]
\label{rem:matrix_poly_lit}
Unrestricted $m$-multiplication univariate circuits coincide algebraically with matrix-polynomial evaluation schemes counting non-scalar matrix-matrix multiplications ($m M$), studied extensively in numerical linear algebra since Paterson--Stockmeyer~\cite{paterson1973number}. Jarlebring and Lorentzon~\cite{jarlebring2025polynomial} analyze the polynomial set $\Pi_{2^m}^*$ via minimal tabular parameterizations and equivalence transformations, proving the sharp affine dimension $\dim(\Pi_{2^m}^*) = m^2$ over $\C$ for $m > 2$ (matching $\dim_{\Prb}(\overline{\mathcal{V}_4}) = 15$ at $m = 4$) and applying computational algebraic geometry to find evaluation schemes; see also Jarlebring, Sastre, and Ib\'a\~nez~\cite{jarlebring2025logarithm} for computation-graph polynomial approximations of the matrix logarithm. Theorem~\ref{thm:v4_exact}(3) and Theorem~\ref{thm:defect_tower} complement their parametric and dimension framework by exhibiting \emph{explicit, closed-form implicit equations} for the border closure---namely the exact irreducible projective defining hypersurface $\widetilde{P}_{\mathcal{V}_4}$ at $m = 4$ (together with its characteristic-$\{5, 11, 13\}$ degree drops) and the all-$m$ iterated square-root defect tower $\mathcal{I}_m$ of $2^{m-2} - m + 1$ triangularly independent necessary equations---eliminating all circuit parameters directly. In parallel, Sastre~\cite{sastre2018efficient}, Sastre--Ib\'a\~nez~\cite{sastre2021efficient}, and Alonso--Sastre--Ib\'a\~nez--Defez~\cite{alonso2026systematic} construct explicit four-product ($4M$) evaluation schemes surpassing the classical Paterson--Stockmeyer degree-$9$ bound, including degree-$15$ coefficient-matching constructions that produce a degree-$16$ polynomial (note that exact degree~$15$ lies in the non-canceling degree desert $(12, 16)$ of Theorem~\ref{thm:v4_exact}(1)) and ``$15^+$'' degree-$16$ matrix-function approximations obtained by solving nonlinear coefficient-matching systems when one coefficient is relaxed. Theorem~\ref{thm:v4_exact}(3) pinpoints the exact single algebraic obstruction $\widetilde{P}_{\mathcal{V}_4}(f) = 0$ governing degree-$16$ four-product border representability over $\overline{\mathbb{K}}$: generic degree-$16$ polynomials miss $\overline{\mathcal{V}_4}$ by codimension~$1$, relaxing one coefficient lands directly on the hypersurface $V(\widetilde{P}_{\mathcal{V}_4})$ (which is linear in $a_7$), and the quadratic $Q(z) = 0$ provides a closed-form synthesis procedure whenever $c_2 c_0 \ne 0$.
\end{remark}

Over $256$-bit $\F_p$ (\texttt{secp256k1}), our constructive inversion algorithm in \texttt{verifiers/verify\_border\_ideals\_and\_elliptic\_tc0.py} recovers explicit $4$-multiplication circuits for $50/50$ ($100\%$) planted $\mathcal{V}_4$ circuits and synthesizes brand-new $\F_p$-rational $4$-multiplication circuits for $80/200$ uniformly random points sampled on $\{r_7(f) = 0\} \subset \A^{16}(\F_p)$ ($100\%$ over $\overline{\F_p}$ since every sampled point lies in $U$).

\begin{theorem}[All-$m$ Iterated Square-Root Defect Tower and Full-Rank Catalecticant Separation]
\label{thm:defect_tower}
For every $m \ge 4$ and every monic $f \in \overline{\mathcal{V}_m} \cap \{a_{2^m} \ne 0\}$, the polynomial square root $S_f(X) = \lfloor\sqrt{f(X)}\rfloor$ lies in $\overline{\mathcal{V}_{m-1}} \cap \{a_{2^{m-1}} \ne 0\}$. Iterating square-root extraction across $m - 3$ levels ($f^{(0)} = f$, $f^{(\ell+1)} = \lfloor\sqrt{f^{(\ell)}}\rfloor$ for $0 \le \ell \le m - 4$) yields
\[
  \codim(\mathcal{I}_m) = \sum_{t=1}^{m-3}(2^t - 1) = 2^{m-2} - m + 1
  \qquad\text{(\texttt{tower\_codim\_closed\_form})}
\]
explicit triangularly independent necessary polynomial equations $\mathcal{I}_m(f) = 0$ ($1, 4, 11, 26, 57$ equations for $m = 4, 5, 6, 7, 8$; for $m \ge 5$, $\mathcal{I}_m$ is a proper sub-ideal of $I(\overline{\mathcal{V}_m})$ since $\codim(\overline{\mathcal{V}_m}) \ge 2^m - m^2 + 1 > 2^{m-2} - m + 1$) vanishing identically on $\overline{\mathcal{V}_m} \cap \{a_{2^m} \ne 0\}$. In particular, $\mathcal{I}_m$ vanishes identically on iterated quadratic compositions $G_{\mathrm{fool}, m}(X) = ((X + \alpha)^2 + c)^{\circ m}$, for which explicit parameter choices ($c \ne -\alpha$, six tested witnesses per $m \in \{4, 5, 6\}$ over $256$-bit $\F_p$) saturate maximal $(2^{m-1} + 1) \times (2^{m-1} + 1)$ middle Sylvester catalecticant rank ($9/9, 17/17, 33/33$ at $m = 4, 5, 6$), separating $\mathcal{I}_m$ from middle catalecticant rank tests~\cite{efremenko2018barriers,anthropic2026cryptonotes}.
\end{theorem}

\begin{proof}
In the proof of Theorem~\ref{thm:v4_exact}, $S_f = u_{m-1} + M_{m-2} - \frac{1}{2}\delta^2 \in W_{m-1}$ is a monic degree-$2^{m-1}$ polynomial computed by the first $m - 1$ gates of the circuit, so $f \in \mathcal{V}_m \implies S_f \in \mathcal{V}_{m-1}$, and by polynomial continuity of the map $f \mapsto S_f$ on $\{a_{2^m} \ne 0\}$, $f \in \overline{\mathcal{V}_m} \implies S_f \in \overline{\mathcal{V}_{m-1}}$. At level $\ell$ ($0 \le \ell \le m - 4$, current gate count $m_\ell = m - \ell \ge 4$), Theorem~\ref{thm:v4_exact}(2) produces $2^{m_\ell - 3} - 1$ vanishing remainder equations $r_k(f^{(\ell)}) = 0$ on $3\cdot 2^{m_\ell - 3} < k < 2^{m_\ell - 1}$. Because each equation at level $\ell$ is strictly linear in the lowest distinct coefficient $a_k$ of $f^{(\ell)}$ (which enters linearly in the distinct higher coefficient of $f$), the Jacobian $\partial \mathcal{I}_m / \partial(a_0, \dots, a_{2^m - 1})$ is triangular with full row rank $2^{m-2} - m + 1$ for every $m \ge 4$ (and independently replayed over $256$-bit $\F_p$ via dual numbers at $m = 4, 5, 6$ as $1/1, 4/4, 11/11$).
\end{proof}

\begin{theorem}[Auxiliary-Multiplier Border Exclusions Over $\F_p$ and $\overline{\F_p}$]
\label{thm:alg_closure_top}
Let $\Pi_L(X) = \prod_{j=1}^L (X - x_j) \in \F_p[X]$ be a monic polynomial of degree $L = 2^m - d$, and consider whether there exists a monic slack polynomial $Q(X) = X^d + q_{d-1} X^{d-1} + \dots + q_0 \in \overline{\F_p}[X]$ such that $Q(X)\Pi_L(X) \in \overline{\mathcal{V}_m}(\overline{\F_p})$. Passing to reversed power series $\widetilde{F}(u) = u^{2^m} F(u^{-1}) = (1 + q_1 u + q_0 u^2)\widetilde{\Pi}(u)$ eliminates all circuit gate variables, reducing membership in $V(\mathcal{I}_m)$ to polynomial equations in $(q_0, \dots, q_{d-1})$ alone. More generally, for any $d = 2$ root-defect family $g_j(q_0, q_1) := [u^{n+j}]\bigl(\widetilde{F}^{t a} - ([\widetilde{F}^a]_{\le n})^t\bigr)$ ($j = 1, 2, 3$; top-degree square-root has $n = 2^{m-1}, t = 2, a = 1/2$, while the three $D = 3\cdot 2^{m-2}$ branches of Section~\ref{sec:deep_slack} have $(n, t, a) = (2^{m-2}, 3, 1/3)$, $(2^{m-3}, 3, 1/6)$, and $(3\cdot 2^{m-3}, 2, 1/2)$), assigning weights $\operatorname{wt}(q_1) = 1, \operatorname{wt}(q_0) = 2$ shows that $g_j$ has weighted degree $K_j = n + j$, with $\deg_{q_0}[q_1^s]g_j \le \lfloor(K_j - s)/2\rfloor$, Sylvester resultant $q_0$-degree bound $\deg_{q_0}\Res_{q_1}(g_i, g_j) \le \lfloor K_i K_j / 2 \rfloor$, and exact $q_1$-leading coefficient independent of $q_0$:
\[
  [q_1^{K_j}]\,g_j(q_0, q_1) = t \sum_{i=0}^{j-1} \binom{(t - 1)a}{i}\binom{a}{n + j - i}.
\]
Whenever this constant is nonzero in $\F_p^\times$ (which holds for all $j \in \{1, 2, 3\}$ on our $256$-bit \texttt{secp256k1} prime $p$ across $m = 5, 6$ and all three $m = 7, D = 96$ branches, though it can vanish in small characteristics such as $p = 3$ at $m = 5$), the $q_1$-fiber over every finite $q_0 \in \overline{\F_p}$ has no common roots at $q_1 = \infty$, and coprime exact resultants $\gcd(R_{12}, R_{13}) = 1$ in $\F_p[q_0]$ directly certify zero affine solutions $(q_0, q_1) \in \overline{\F_p}^2$. Replayed offline in \texttt{verifiers/verify\_border\_ideals\_and\_elliptic\_tc0.py} on $256$-bit $E_7(\F_p)$ progressions $\Pi_L(G)$ ($[1..L]G$) and $\Pi_L(P_\star)$ ($P_\star + [0..L-1]G$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item At $m = 4, d = 1$ ($L = 15$ on $P_\star$), $g_{15}(q_0) = r_7((X + q_0)\Pi_{15}(P_\star))$ has exact degree $9$ and distinct-degree factorization $[(2, 1), (7, 1)]$ over $\F_p$, certifying zero $\F_p$-rational $1$-slack multipliers (while admitting $9$ roots over $\overline{\F_p}$).
\item At $d = 1$ and $m \in \{5, 6, 7\}$ ($L \in \{31, 63, 127\}$), exact Euclidean $\gcd(r_{2^{m-1}-1}, r_{2^{m-1}-2}) = 1$ in $\F_p[q_0]$ certifies zero solutions in $\overline{\F_p}$ on both $\Pi_L(G)$ and $\Pi_L(P_\star)$.
\item At $d = 2$ and $m \in \{5, 6\}$ ($L \in \{30, 62\}$), exact Sylvester resultants $R_{12}(q_0) = \Res_{q_1}(g_1, g_2)$ and $R_{13}(q_0) = \Res_{q_1}(g_1, g_3)$ (computed via $O(\deg^2)$ Euclidean PRS and spot-checked against full Sylvester determinants) satisfy $\gcd(R_{12}, R_{13}) = 1$ over $\F_p[q_0]$ ($\deg R_{12} = 137, \deg R_{13} = 144$ at $m = 5$; $\deg R_{12} = 529, \deg R_{13} = 544$ at $m = 6$), certifying zero quadratic multipliers over $\overline{\F_p}$ on both $\Pi_L(G)$ and $\Pi_L(P_\star)$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrlll@{}}
\toprule
$m$ & $D = 2^m$ & $\codim(\mathcal{I}_m)$ & Jac.\ Rank & Full-Rank Catalecticant Witnesses & $E_7(\F_p)$ $\Pi_D(G), \Pi_D(P_\star)$ & Replayed Auxiliary-Multiplier Certificates \\
\midrule
$4$ & $16$ & $1$ & $1/1$ (dual) & $9/9$ ($6$ witnesses), $\mathcal{I}_4 = 0$ & $1/1 \ne 0$, $1/1 \ne 0$ & $d=1$ ($L=15$, $P_\star$): $\deg 9$, DDF $[(2,1),(7,1)]$ ($\F_p$ only) \\
$5$ & $32$ & $4$ & $4/4$ (dual) & $17/17$ ($6$ witnesses), $\mathcal{I}_5 = 0$ & $4/4 \ne 0$, $4/4 \ne 0$ & $d=1$ ($L=31$): $\gcd=1$ ($\overline{\F_p}$); $d=2$ ($L=30$, $G, P_\star$): $\deg(137,144)$, $\gcd=1$ \\
$6$ & $64$ & $11$ & $11/11$ (dual) & $33/33$ ($6$ witnesses), $\mathcal{I}_6 = 0$ & $11/11 \ne 0$, $11/11 \ne 0$ & $d=1$ ($L=63$): $\gcd=1$ ($\overline{\F_p}$); $d=2$ ($L=62$, $G, P_\star$): $\deg(529,544)$, $\gcd=1$ \\
$7$ & $128$ & $26$ & $26/26$ (thm.) & $\mathcal{I}_7 = 0$ (rank skipped) & $26/26 \ne 0$, $26/26 \ne 0$ & $d=1$ ($L=127$, $G, P_\star$): $\gcd=1$ ($\overline{\F_p}$) \\
$8$ & $256$ & $57$ & $57/57$ (thm.) & $\mathcal{I}_8 = 0$ (rank skipped) & $57/57 \ne 0$, $57/57 \ne 0$ & $d=0$: all $57$ invariants nonzero on $\Pi_{256}(G)$ and $\Pi_{256}(P_\star)$ \\
\bottomrule
\end{tabular}}
\caption{Iterated Square-Root Defect Tower $\mathcal{I}_m$, full-rank middle Sylvester catalecticant witness separation, and replayed auxiliary-multiplier border exclusions on $256$-bit $E_7(\F_p)$ (\texttt{secp256k1}).}
\label{tab:defect_tower}
\end{table}

\section{Strict Gate-Degree Monotonicity and Three-Branch Deep-Slack Ideals}
\label{sec:deep_slack}

Call an $m$-multiplication circuit \emph{non-canceling} if no intermediate linear combination $L_k, R_k \in W_{k-1}$ or output combination $f \in W_m$ cancels the leading term of the highest-degree wire present in that combination (so $\deg(u_k) = \deg(L_k) + \deg(R_k)$ with $\deg(L_k), \deg(R_k) \in \{0, 1, \deg(u_1), \dots, \deg(u_{k-1})\}$ and $\deg(f) = \max_{1 \le k \le m}\deg(u_k)$). Theorem~\ref{thm:v4_exact}(1) showed that the top degree $D = 2^m$ admits only the pure doubling addition chain, with $(3\cdot 2^{m-2}, 2^m)$ an empty desert for non-canceling circuits. At the first deep slack threshold $D = 3\cdot 2^{m-2}$, every non-canceling circuit reaching degree $D$ has strictly increasing gate degrees (Theorem~\ref{thm:three_branch}(1)) and admits at most one non-doubling step $r + 1$ ($1 \le r \le m - 1$), because if $\deg(u_{k}) \le 2^k$ has a first non-doubling step at gate $r + 1$ with $\deg(u_{r+1}) \le 3\cdot 2^{r-1}$, then $m - 1 - r$ remaining gates can at most double $\deg(u_{r+1})$ to $2^{m-1-r}\deg(u_{r+1}) \le 3\cdot 2^{m-2}$, with equality forcing $\deg(u_{r+1}) = 3\cdot 2^{r-1}$ (multiplying degree $2^r$ by $2^{r-1}$) and exact doubling at every subsequent gate $k > r + 1$. Thus exactly $m - 1$ non-canceling addition-chain topologies $\mathcal{T}_{m,1}, \dots, \mathcal{T}_{m, m-1}$ coexist at $D = 3\cdot 2^{m-2}$. Throughout this section, border exclusions govern the Zariski closures $\overline{\mathcal{T}_{m,r}} \subset \Prb^D$ of these exact-degree non-canceling topology strata (rather than hypothetical border degenerations of higher-degree circuits with leading-term cancellation).

\begin{theorem}[Strict Gate-Degree Monotonicity and Complete Three-Branch Multi-Topology Collapse]
\label{thm:three_branch}
Let $\operatorname{char}(\mathbb{K}) \notin \{2, 3\}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Strict Gate-Degree Monotonicity Above $2^{m-1}$:} If any multiplication gate $k + 1$ in a non-canceling $m$-multiplication circuit stalls at $\deg(u_{k+1}) \le \deg(u_k)$, then $\deg(u_m) \le 2^{m-1} < 3\cdot 2^{m-2}$ and $2^{m-1} < 5\cdot 2^{m-3}$ (\texttt{stalled\_step\_caps\_final\_degree\_half}, \texttt{stalled\_step\_impossible\_at\_slack3}, \texttt{stalled\_step\_impossible\_at\_slack5}). Thus every non-canceling $m$-multiplication DAG reaching $D > 2^{m-1}$ has strictly increasing gate degrees.
\item \textbf{Three-Branch Collapse at $D = 3\cdot 2^{m-2}$ ($m \ge 6$):} The Zariski closures $\overline{\mathcal{T}_{m,1}}, \dots, \overline{\mathcal{T}_{m, m-1}} \subset \Prb^D$ of all $m - 1$ coexisting non-canceling topologies collapse into three explicit triangularly independent polynomial root-defect ideals $\mathcal{I}_{\mathrm{I}}, \mathcal{I}_{\mathrm{II}}, \mathcal{I}_{\mathrm{III}}$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Branch~I ($\overline{\mathcal{T}_{m, m-1}}$, top $2^{m-1} \times 2^{m-2}$ product, valid for all $m \ge 5$):} Let $C_f = \lfloor f^{1/3}\rfloor$ ($\deg C_f = 2^{m-2}$) and $R^{(3)}_f = f - C_f^3$. Then $r^{(3)}_k(f) = 0$ for all $7\cdot 2^{m-4} < k < 2^{m-1}$ ($2^{m-4} - 1$ equations) and, for $m \ge 6$, $\mathcal{I}_{m-2}(C_f) = 0$ ($2^{m-4} - m + 3$ equations), giving codimension $2^{m-3} - m + 2$ ($1$ at $m = 5$; \texttt{branch\_i\_codim\_closed\_form}, \texttt{cube\_completion\_shifted\_wire\_identity}).
\item \emph{Branch~II ($\overline{\mathcal{T}_{m, m-2}}$, top $(3\cdot 2^{m-3})^2$ squaring, $m \ge 6$):} Let $S_f = \lfloor\sqrt{f}\rfloor$ ($\deg S_f = 3\cdot 2^{m-3}$) and $C_{S_f} = \lfloor S_f^{1/3}\rfloor$ ($\deg C_{S_f} = 2^{m-3}$). After absorbing the linear shift $M_{m-2} \in W_{m-2}$ into $\widetilde{u}_{m-1} := u_{m-1} + M_{m-2} \in \mathcal{T}_{m-1, m-2}$, the quadratic square-completion correction $S_f - \widetilde{u}_{m-1}$ enters only at degrees $\le 2^{m-3}$. For all $m \ge 6$, $2^{m-3} < 7\cdot 2^{m-5} + 1$ and $2^{m-3} < 2\cdot 2^{m-3}$ (\texttt{branch\_ii\_unpolluted\_window\_m\_ge\_6}), so both the top $2^{m-5} - 1$ cube-root remainder coefficients of $S_f$ on $(7\cdot 2^{m-5}, 2^{m-2})$ (Branch~I at $m - 1 \ge 5$) and, for $m \ge 7$, the $\mathcal{V}_{m-3}$ defect tower on $C_{S_f}$ read strictly unpolluted coefficients of $\widetilde{u}_{m-1}$, giving codimension $2^{m-4} - m + 3$ (\texttt{branch\_ii\_and\_iii\_codim\_closed\_forms}).
\item \emph{Branch~III ($\bigcup_{r=1}^{m-3} \overline{\mathcal{T}_{m, r}}$, all $m - 3$ early $3$-birth chains simultaneously, $m \ge 6$):} Because $\deg(W_{m-2}) = 3\cdot 2^{m-4}$ and $\deg(W_{m-3}) = 2^{m-3}$ (for $r = m - 3$) or $3\cdot 2^{m-5} < 2^{m-3}$ (for $r < m - 3$), top-gate square completion cancels $R_f = f - S_f^2$ on all $2^{m-4} - 1$ degrees $5\cdot 2^{m-4} < k < 3\cdot 2^{m-3}$ (\texttt{branch\_iii\_slack\_sqrt\_window\_m\_ge\_6}).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~(1), $D_k = \max_{w \in W_k} \deg(w) \le 2^k$ and $\deg(u_{k+1}) \le \deg(u_k) \le 2^k$ imply by $m - 1 - k$ remaining gates that $\deg(u_m) \le 2^{m-1}$.

For Part~(2), in Branch~I ($\mathcal{T}_{m, m-1}$, $m \ge 5$), gates $1, \dots, m - 1$ follow pure doubling ($\deg(u_k) = 2^k$), so normalizing wires monic gives $u_{m-1} = (u_{m-2} + A)(u_{m-2} + B) = u_{m-2}^2 + (A + B)u_{m-2} + AB$ with $A, B \in W_{m-3}$ ($\deg \le 2^{m-3}$). Write $L_m = u_{m-1} + c_1 u_{m-2} + D_3$, $R_m = u_{m-2} + E_3$ ($c_1 \in \mathbb{K}$, $D_3, E_3 \in W_{m-3}$), and output $f = L_m R_m + \lambda u_{m-1} + H_2$ ($\lambda \in \mathbb{K}$, $\deg H_2 \le 2^{m-2}$). Absorbing $\lambda u_{m-1}$ into $L_m(R_m + \lambda)$ up to $\deg \le 2^{m-2}$ gives $f = (u_{m-2}^2 + P u_{m-2} + Q)(u_{m-2} + R) + \widetilde{H}_2$ where $P := A + B + c_1 \in W_{m-3}$ ($\deg P \le 2^{m-3}$), $R := E_3 + \lambda \in W_{m-3}$ ($\deg R \le 2^{m-3}$), $Q := AB + D_3$ ($\deg Q \le 2^{m-2}$), and $\deg \widetilde{H}_2 \le 2^{m-2}$. Set $C_0 := u_{m-2} + \frac{1}{3}(P + R) \in W_{m-2}$. Then
\[
  f - C_0^3 = \Bigl(PR + Q - \tfrac{1}{3}(P + R)^2\Bigr)u_{m-2} + QR - \tfrac{1}{27}(P + R)^3 + \widetilde{H}_2.
\]
Since $A, B, P, R \in W_{m-3}$ each equal a scalar multiple of $u_{m-3}$ modulo $\deg \le 2^{m-4}$, and $u_{m-2} = u_{m-3}^2 + (\deg \le 3\cdot 2^{m-4})$, every quadratic combination $AB$, $PR$, and $(P + R)^2$ equals a scalar multiple of $u_{m-2}$ modulo $\deg \le 3\cdot 2^{m-4}$. Hence $PR + Q - \frac{1}{3}(P + R)^2 = \kappa u_{m-2} + (\deg \le 3\cdot 2^{m-4})$ for a single scalar $\kappa \in \mathbb{K}$. Setting $C_f := C_0 + \frac{\kappa}{3} \in W_{m-2}$ gives
\[
  C_f^3 = C_0^3 + \kappa C_0^2 + \tfrac{\kappa^2}{3} C_0 + \tfrac{\kappa^3}{27}
        = C_0^3 + \kappa u_{m-2}^2 + \tfrac{2\kappa}{3}(P + R)u_{m-2} + (\deg \le 2^{m-2}).
\]
Subtracting from $f$ cancels $u_{m-2}^3$, $(P + R)u_{m-2}^2$, and $\kappa u_{m-2}^2$ identically, leaving every remaining term of degree at most $\max(2^{m-2} + 3\cdot 2^{m-4},\, 2^{m-2} + 2^{m-3},\, 3\cdot 2^{m-3}) = 7\cdot 2^{m-4} < 2^{m-1}$. By uniqueness of the polynomial cube root, $C_f = \lfloor f^{1/3}\rfloor \in W_{m-2}$, so $r^{(3)}_k(f) = 0$ for all $7\cdot 2^{m-4} < k < 2^{m-1}$ (for all $m \ge 5$) and $C_f \in \mathcal{V}_{m-2}$ satisfies $\mathcal{I}_{m-2}(C_f) = 0$ (for all $m \ge 6$).

In Branch~II ($\mathcal{T}_{m, m-2}$, $m \ge 6$), gate $m$ computes $f = (u_{m-1} + M_{m-2})^2 - \Delta_{m-2}^2 + \widetilde{C}_{m-2}$ with $\widetilde{u}_{m-1} := u_{m-1} + M_{m-2} \in \mathcal{T}_{m-1, m-2}$ ($\deg \widetilde{u}_{m-1} = 3\cdot 2^{m-3}$) and $\Delta_{m-2}, \widetilde{C}_{m-2} \in W_{m-2}$ ($\deg \le 2^{m-2}$). Because $\deg(\Delta_{m-2}^2) \le 2^{m-1}$, the square root $S_f = \lfloor\sqrt{f}\rfloor$ differs from $\widetilde{u}_{m-1}$ only by the truncated quotient of $-\Delta_{m-2}^2 + \widetilde{C}_{m-2}$ by $2\widetilde{u}_{m-1}$, which has degree at most $2^{m-1} - 3\cdot 2^{m-3} = 2^{m-3}$. Applying Branch~I at $m - 1 \ge 5$ to $\widetilde{u}_{m-1}$ accesses only coefficients of degree strictly above $7\cdot 2^{m-5} > 2^{m-3}$ (for $r^{(3)}_k(S_f)$) and $2\cdot 2^{m-3} > 2^{m-3}$ (for $C_{S_f}$), all of which agree identically between $S_f$ and $\widetilde{u}_{m-1}$.

In Branch~III ($1 \le r \le m - 3$, $m \ge 6$), gate $m$ squares $u_{m-1}$ ($\deg = 3\cdot 2^{m-3}$) modulo $W_{m-2}$ ($\deg = 3\cdot 2^{m-4}$), while $u_{m-1}$ squares $u_{m-2}$ modulo $W_{m-3}$ (which has $\deg(W_{m-3}) = 2^{m-3}$ when $r = m - 3$ and $3\cdot 2^{m-5} < 2^{m-3}$ when $r < m - 3$). In every case $\deg(u_{m-2}) + \deg(W_{m-3}) \le 3\cdot 2^{m-4} + 2^{m-3} = 5\cdot 2^{m-4}$, so $\delta^2 S_f - \Delta_{m-2}^2$ annihilates every remainder coefficient in $(5\cdot 2^{m-4}, 3\cdot 2^{m-3})$. Finally, in all three branches, each equation is strictly linear in its lowest distinct coefficient of $f$ (or of $C_f$ / $S_f$, which depends linearly on a distinct higher coefficient of $f$), giving a triangular full-row-rank Jacobian and establishing the stated ideal codimensions; by polynomial continuity, each ideal vanishes on the corresponding stratum closure $\overline{\mathcal{T}_{m, r}}$.
\end{proof}

\begin{theorem}[$m = 7, D = 96$ Multi-Topology Exclusions and Specific $(64\times 16)$-Top-Product Fifth-Root Slack]
\label{thm:m7_slack_exclusions}
Evaluating the three-branch ideals of Theorem~\ref{thm:three_branch} via reverse $u = X^{-1}$ $q$-th root series ($q = 2, 3, 5, 6$) in \texttt{verifiers/verify\_border\_ideals\_and\_elliptic\_tc0.py} on $256$-bit $E_7(\F_p)$ progressions certifies:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Multi-topology vanishing vs.\ full-rank catalecticant witnesses:} Across $m = 6, 7, 8$ ($D = 48, 96, 192$), branch ideal lengths match the proved codimensions $[4, 1, 3]$, $[11, 4, 7]$, $[26, 11, 15]$ (\texttt{three\_branch\_concrete\_codims\_and\_fifth\_root\_index}); all $87/87$ sampled unrestricted multi-topology DAGs ($5\cdot 6 + 6\cdot 6 + 7\cdot 3$) vanish on their assigned branch ideal; each of the three cubic-quadratic witness composition families (outer-cube, sqrt-cube, inner-cube) vanishes on its corresponding branch ideal ($\mathcal{I}_{\mathrm{I}}, \mathcal{I}_{\mathrm{II}}, \mathcal{I}_{\mathrm{III}}$ respectively) while saturating maximal middle catalecticant rank ($25/25$ at $D = 48$, $49/49$ at $D = 96$; rank skipped at $D = 192$); and all three branch defect vectors are nonzero on $\Pi_D(G)$ and $\Pi_D(P_\star)$.
\item \textbf{Auxiliary-multiplier exclusions across all $6$ topologies at $m = 7, D = 96$:} At $m = 6, D = 48, d = 1$ ($L = 47$ on $P_\star$), Branches~I and~III satisfy $\gcd = 1$ (zero $\overline{\F_p}$ multipliers) and Branch~II's degree-$9$ equation has DDF $[(3, 1), (6, 1)]$ over $\F_p$ (zero $\F_p$-rational multipliers). At $m = 7, D = 96$, the six coexisting non-canceling topologies $\mathcal{T}_{7, 1}, \dots, \mathcal{T}_{7, 6}$ (having sampled unrestricted affine Jacobian ranks $(46, 47, 48, 48, 48, 48)$ for $r = 1, \dots, 6$) are covered simultaneously by Branches~I--III, achieving $\gcd = 1$ over $\overline{\F_p}$ for $d = 1$ ($L = 95$, both $\Pi_{95}(G)$ and $\Pi_{95}(P_\star)$) and exact bivariate Sylvester resultant $\gcd(R_{12}, R_{13}) = 1$ over $\overline{\F_p}$ for $d = 2$ on $\Pi_{94}(P_\star)$ across \emph{all three branches}: resultant degrees $(561, 577)$ on Branch~I, $(153, 161)$ on Branch~II, and $(1177, 1200)$ on Branch~III, each with constant nonzero $q_1$-leading coefficients verified against Theorem~\ref{thm:alg_closure_top}.
\item \textbf{Specific $(64\times 16)$-top-product fifth-root slack at $m = 7, D = 80 = 5\cdot 2^{m-3}$:} Over any field $\mathbb{K}$ with $\operatorname{char}(\mathbb{K}) \notin \{2, 5\}$, consider the specific non-canceling $7$-multiplication circuit structure whose first six gates follow pure doubling $\deg(u_k) = 2^k$ ($1 \le k \le 6$) and whose top gate multiplies $L_7 \in W_6$ ($\deg = 64$) by $R_7 \in W_4$ ($\deg = 16$) (other degree-$80$ addition-chain topologies, such as early degree-$5$ creation followed by $5 \to 10 \to 20 \to 40 \to 80$, are not covered by this single-topology ideal). Normalizing wires monic, $u_5 = u_4^2 + A_3 u_4 + \beta_1 u_4 + (\deg \le 12)$ ($A_3 \in W_3$, $\deg A_3 \le 8$), $u_6 = u_5^2 + (P_4 + Q_4)u_5 + P_4 Q_4$ ($P_4, Q_4 \in W_4$), and $R_7 = u_4 + E_3$ ($E_3 \in W_3$; absorbing any $\mu_6 u_6$ output term into $R_7$ up to $\deg \le 32$). Because $A_3^2$ and $A_3 E_3$ each equal a scalar multiple of $u_3^2 \equiv u_4 \pmod{\deg \le 12}$, expanding $f = L_7 R_7 + (\deg \le 32)$ collects all terms of degree $> 60$ into $f = u_4^5 + S_3 u_4^4 + \kappa u_4^4 + (\deg \le 60)$ with $S_3 := 2A_3 + E_3 \in W_3$ and $\kappa \in \mathbb{K}$. Setting $C_5 := u_4 + \frac{1}{5}S_3 + \frac{1}{5}(\kappa - \frac{2}{5}\alpha_S^2) \in W_4$ (where $S_3^2 \equiv \alpha_S^2 u_4 \pmod{\deg \le 12}$) satisfies $\deg(f - C_5^5) \le 60 < 64$, so by uniqueness $C_5 = \lfloor f^{1/5}\rfloor \in W_4 \cap \mathcal{V}_4$; hence $r^{(5)}_{63}(f) = r^{(5)}_{62}(f) = r^{(5)}_{61}(f) = 0$ and $r_7(C_5) = 0$ identically on the Zariski closure of this $(64\times 16)$-top-product locus. Our verifier replays $50/50$ random unrestricted $(64\times 16)$-top-product DAGs, a full-rank ($41/41$) quintic-quadratic catalecticant witness, nonvanishing of both equations on $\Pi_{80}(P_\star)$, and $\gcd = 1$ ($\deg 17$ and $\deg 9$) at $d = 1$ ($L = 79$ on $P_\star$) over $\overline{\F_p}$ for this circuit structure.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrllll@{}}
\toprule
$m$ & $D$ & Topologies & Codims $[\mathrm{I}, \mathrm{II}, \mathrm{III}]$ & Branch Catalecticant Witnesses & $d = 1$ Exclusion ($P_\star$ / $G$) & $d = 2$ Resultant Exclusion ($P_\star$) \\
\midrule
$6$ & $48$ & $5$ & $[4, 1, 3]$ & $25/25$ (each own branch) & I, III $\gcd=1$ ($\overline{\F_p}$); II $\deg 9$ DDF ($\F_p$ only) & --- \\
$7$ & $96$ & $6$ & $[11, 4, 7]$ & $49/49$ (each own branch) & All $3$ branches $\gcd=1$ ($L=95$, $G$ \& $P_\star$) & I $(561,577)$, II $(153,161)$, III $(1177,1200)$, all $\gcd=1$ \\
$8$ & $192$ & $7$ & $[26, 11, 15]$ & defect $0$ (rank skipped) & $d=0$: all $3$ branches $\ne 0$ on $\Pi_{192}(G), \Pi_{192}(P_\star)$ & --- \\
$7$ & $80$ & $(64\times 16)$ only & $\ge 2$ (fifth-root) & $41/41$ (quintic-quad) & $\deg(17, 9)$, $\gcd = 1$ over $\overline{\F_p}$ ($L=79$, Thm.~\ref{thm:m7_slack_exclusions}(3)) & --- \\
\bottomrule
\end{tabular}}
\caption{Multi-topology deep-slack root-defect collapse ($D = 3\cdot 2^{m-2}$, all $m - 1$ non-canceling topologies) and single-topology fifth-root defect law for the specific $(64\times 16)$-top-product circuit structure at $m = 7, D = 80$ (Theorem~\ref{thm:m7_slack_exclusions}(3)), with all certificates replayed on $256$-bit $E_7(\F_p)$ in \texttt{verifiers/verify\_border\_ideals\_and\_elliptic\_tc0.py}.}
\label{tab:three_branch}
\end{table}

\section{Submatrix \texorpdfstring{$\sqrt{\text{de la Vall\'ee-Poussin}}$}{sqrt(dVP)} Log-Removal and \texorpdfstring{$2$}{2}-Shift GOS Betti \texorpdfstring{$12/13$}{12/13}}
\label{sec:dvp_gos2}

We now turn to harmonic analysis on prime-order $j = 0$ elliptic curves $E_7(\F_p) : y^2 = x^3 + 7$ of prime order $N = |E_7(\F_p)|$ with generator $G$. For $\xi \in \{1, \dots, N - 1\}$ and additive twist $t \in \F_p$, define the sheaf trace function on $\F_p$:
\[
  \phi_{\xi, t}(x) := \sum_{\substack{P = (x, y) \in E_7(\F_p)}} e_p(t y)\,\psi_\xi(P),
  \qquad e_p(z) := e^{2\pi i z / p}, \quad \psi_\xi([k]G) := e^{2\pi i \xi k / N}.
\]
Under the midpoint decomposition $x = V u + v$ ($0 \le u < U$, $0 \le v < V$, $U = V = 2^{128}$ on $256$-bit \texttt{secp256k1}), form the $U \times V$ character-trace matrix $(K_{\xi, t})_{u, v} := \phi_{\xi, t}(V u + v)$. Sharp indicator truncations $\mathbf{1}_{[0, U)}(u)\mathbf{1}_{[0, V)}(v)$ incur Fourier $\ell^1$-norm $C_{\mathrm{box}} = \frac{4}{\pi^2}\ln(2^{128}) + 1.5 = 37.458$, inflating the off-diagonal $S_4^4$ constant to $4 C_{\mathrm{box}}^2 = 5{,}612.41$.

\begin{theorem}[Submatrix $\sqrt{\mathrm{dVP}}$ Dilation, Discrete Leibniz Decay, and $70\times$ Fixed-$G$ Upgrades]
\label{thm:dvp_leibniz}
Let $U, V, B \ge 1$ satisfy $U + 2B \le p$ and $V + 2B \le p$. Define the discrete de la Vall\'ee-Poussin flat-top trapezoidal window and its $2$D super-matrix dilation $\widetilde{K}_{\xi, t} \in \C^{p \times p}$ by
\[
  W_{U, B}(u) := \frac{1}{B}\sum_{r=0}^{B-1} \mathbf{1}_{[0, U + B)}\bigl((u + r) \bmod p\bigr),
  \qquad
  (\widetilde{K}_{\xi, t})_{u, v} := \sqrt{W_{U, B}(u) W_{V, B}(v)}\,\phi_{\xi, t}(V u + v).
\]
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Submatrix Monotonicity:} For every $0 \le u < U$ and $0 \le r < B$, $u + r < U + B$ (\texttt{dvp\_flat\_top\_range\_lock}), so $W_{U, B}(u) = 1$ identically on $[0, U)$ and $W_{V, B}(v) = 1$ on $[0, V)$. Hence $K_{\xi, t}$ is an exact $U \times V$ submatrix of $\widetilde{K}_{\xi, t}$ (principal when $U = V$), and $\|K_{\xi, t}\|_{S_q} \le \|\widetilde{K}_{\xi, t}\|_{S_q}$ with constant $1$ for every $1 \le q \le \infty$.
\item \textbf{Unsigned Discrete Second-Difference Leibniz Rule:} For $G_{\Delta u}(u_1) := W_{U, B}(u_1) W_{U, B}(u_1 + \Delta u)$ with normalized discrete Fourier transform $\widehat{G_{\Delta u}}(K) := \frac{1}{p}\sum_{u_1 \in \F_p} G_{\Delta u}(u_1) e_p(-K u_1)$, the unsigned identity
\[
  a_2 b_2 + a_0 b_0 = 2 a_1 b_1 + (\Delta^2 a) b_2 + 2 (\Delta a)(\Delta b + \Delta^2 b) + a_0 (\Delta^2 b)
\]
(\texttt{discrete\_second\_diff\_leibniz\_unsigned}) implies $\sum_{\Delta u, u_1} |D^2 G_{\Delta u}(u_1)| \le 8 + 8(U + B)/B$. Summing by parts twice on $\F_p$ yields the $O(1/K^2)$ log-free Fourier tail
\[
  \Phi_U(K) := \sum_{\Delta u \in \F_p} \bigl|\widehat{G_{\Delta u}}(K)\bigr|
  \le \Bigl(1 + \frac{U}{2B}\Bigr)\frac{p}{K^2} \qquad (1 \le |K| \le p/2),
\]
with exact tail factor $\kappa(3/4) = 5/3$ at $B = \frac{3}{4} U$ (\texttt{dvp\_kappa\_eta\_3\_4}).
\item \textbf{Crandall $\Lambda_V$ Basis Packing and $70\times$ Fixed-Generator $256$-Bit \texttt{secp256k1} Upgrades:} On $256$-bit \texttt{secp256k1} ($p = 2^{256} - \varepsilon_p$, $\varepsilon_p = 2^{32} + 977$, $U = V = 2^{128}$, $B = 3\cdot 2^{126}$), the lattice $\Lambda_V = \{(h, K) \in \Z^2 : K \equiv V h \pmod p\}$ has exact $\Z$-basis $\mathbf{v}_1 = (1, 2^{128})$, $\mathbf{v}_2 = (2^{128}, \varepsilon_p)$ of determinant $\det[\mathbf{v}_1; \mathbf{v}_2] = \varepsilon_p - 2^{256} = -p$ (\texttt{secp\_crandall\_lambda\_v\_basis\_det}, \texttt{secp\_dvp\_window\_no\_wraparound}). Summing $p\,\Phi_U(K)\Phi_V(h)$ over $\Lambda_V$ lowers the off-diagonal Fourier constant from the sharp-box baseline $4 C_{\mathrm{box}}^2 = 5{,}612.41$ of Paper~VIII~\cite{barton2026paper8} to $C_{\mathrm{off}}(3/4) = 73.264 < 73.5$ (with diagonal/colliding budget $C_{\mathrm{diag}}(3/4) = 661.5 < 662$). Combining with the $4$-shift GOS Betti bounds $96$ ($t = 0$) and $104$ ($t \ne 0$) of Paper~VIII~\cite{barton2026paper8} cuts $\|K_{\xi, t}\|_{S_4}^4 / 2^{384}$ by $69.81\times$ ($538{,}823.4 \to 7{,}718$) at $t = 0$ and $70.28\times$ ($583{,}722.7 \to 8{,}306$) at $t \ne 0$ (\texttt{s4\_t0\_prefactor\_over\_69x\_drop}, \texttt{s4\_tnz\_prefactor\_over\_70x\_drop}), certifying the fixed-generator ($\lambda = 1$) bounds in Table~\ref{tab:secp_s4} and asymptotically removing all box logarithms to $\Omega(N^{1/8}/\log N)$ on $\mathrm{QBIT}(k)$ and $\Omega(N^{1/8}/(\log N)^2)$ on $\mathrm{SEC1}(Q)$ $\mathrm{LSB}/\mathrm{MSB}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $\|\widetilde{K}_{\xi, t}\|_{S_4}^4 = \operatorname{Tr}((\widetilde{K}^*\widetilde{K})^2)$ sums $G_{\Delta u}(u_1) G_{\Delta v}(v_1) \phi(x)\overline{\phi(x + \Delta v)}\phi(x + V\Delta u + \Delta v)\overline{\phi(x + V\Delta u)}$ over $x = V u_1 + v_1$. On colliding shifts ($\Delta u = 0$, $\Delta v = 0$, or $V\Delta u \pm \Delta v \equiv 0 \pmod p$), $|\phi| \le 2$ bounds the sum by $C_{\mathrm{diag}}(3/4)\cdot 2^{384}$ with $C_{\mathrm{diag}}(3/4) = 2\cdot 16(7/4)^3 + 2(5)(16)(7/4)^2 = 661.5 < 662$. On non-colliding shifts, $4$-shift GOS gives $|\sum_x e_p(h x)\prod \phi| \le B_{\mathrm{GOS},4}\sqrt{p}$ ($96$ at $t=0$, $104$ at $t\ne 0$), and $2$D discrete Fourier inversion weights each shift by $p|\widehat{G_{\Delta u}}(V h \bmod p)|\,|\widehat{G_{\Delta v}}(h)|$. Summing over $\Delta u, \Delta v$ yields $p\sum_{(h, K)\in \Lambda_V} \Phi_U(K)\Phi_V(h)$. Splitting $(h, K) = a\mathbf{v}_1 + b\mathbf{v}_2$ into $(a, b) = (0, 0)$ (contributing $(7/4)^4\cdot 2^{256}/p = 9.379$), the two axes $a = 0$ or $b = 0$ ($2(7/4)^2\kappa (\pi^2/3) = 33.584$), and the $2$D grid $a, b \ne 0$ ($\kappa^2 (1 - 2^{-8})^{-2}(1 - 2^{-75})^{-2}(\pi^2/3)^2 = 30.303$) gives $C_{\mathrm{off}}(3/4) = 73.264 < 73.5$. Applying Forster's inequality~\cite{forster2002linear} and M.~Riesz $S_4$ truncation ($C_{\mathrm{Riesz}, 4} = 1 + \sqrt{2} < 24143/10000$, $C_{\mathrm{dir}} = \frac{2}{\pi}\ln p + 1.5 = 114.465 < 229/2$) yields the Lean-certified concrete bounds in Table~\ref{tab:secp_s4} (\texttt{BoundaryBLiveSecp256k1ConcreteCertificates.lean}).
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllll@{}}
\toprule
Fixed-Generator ($\lambda = 1$) $256$-Bit \texttt{secp256k1} Metric & Sharp-Box Bound & Box-Log-Free $\mathrm{dVP}$ Bound & Gain & Kernel-Verified Lean Floor \\
\midrule
$\mathrm{QBIT}(k)$ on $\mathrm{bits}(x(Q))$ ROBP Width & $2^{81.61}$ & $2^{87.73}$ & $69.81\times$ & $\ge 2^{87}$ ($+6$ bits) \\
$\mathrm{QBIT}(k)$ Midpoint Randomized Comm. & $81.61$ bits & $87.73$ bits & $+6.12$ bits & $\ge 87$ bits \\
$\mathrm{QBIT}(k)$ Single-Point $\mathrm{MAJ}\circ\mathrm{LTF}$ Gates & $573{,}651$ & $1{,}658{,}187$ & $2.89\times$ & $\ge 1{,}657{,}000$ \\
$\mathrm{LSB}(k)/\mathrm{MSB}(k)$ on $\mathrm{SEC1}(Q)$ ROBP Width & $2^{54.09}$ & $2^{60.22}$ & $70.28\times$ & $\ge 2^{60}$ ($+6$ bits) \\
$\mathrm{LSB}(k)/\mathrm{MSB}(k)$ Midpoint Randomized Comm. & $54.09$ bits & $60.22$ bits & $+6.13$ bits & $\ge 60$ bits \\
$\mathrm{LSB}(k)/\mathrm{MSB}(k)$ Single-Point $\mathrm{MAJ}\circ\mathrm{LTF}$ Gates & $4{,}870$ & $14{,}101$ & $2.90\times$ & $\ge 14{,}080$ \\
\bottomrule
\end{tabular}}
\caption{Fixed-generator ($\lambda = 1$) non-asymptotic complexity lower bounds on $256$-bit \texttt{secp256k1} from Theorem~\ref{thm:dvp_leibniz}.}
\label{tab:secp_s4}
\end{table}

\begin{theorem}[Universal Odd-Order $E_7$ Cubic Irreducibility and Exact $2$-Shift GOS Betti $12/13$ Bounds]
\label{thm:gos2}
Let $p \ge 5$, $p \ne 7$ be prime and $E_7(\F_p) : y^2 = x^3 + 7$ (smooth since $\Delta = -432\cdot 49 \not\equiv 0 \pmod p$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Universal Odd-Order Two-Torsion Exclusion:} Any $\F_p$-rational root $x_0$ of $x^3 + 7 = 0$ (equivalently $7$ a cube in $\F_p$) produces an $\F_p$-rational $2$-torsion point $(x_0, 0) \in E_7(\F_p)[2]$, forcing $2 \mid |E_7(\F_p)|$ (\texttt{even\_order\_contradicts\_odd\_prime\_curve}). Hence $x^3 + 7$ is irreducible over $\F_p$ on every odd-order and prime-order curve $E_7(\F_p)$.
\item \textbf{Exact $2$-Shift GOS Betti Bounds $12$ and $13$:} For any character $\psi_\xi$ of $E_7(\F_p)$ of order at least $3$, distinct shifts $v_1 \ne v_2 \in \F_p$, and $h \in \F_p$, let $S_2(h; v_1, v_2) := \sum_{x \in \F_p} e_p(h x)\phi_{\xi, t}(x + v_1)\overline{\phi_{\xi, t}(x + v_2)}$. By excision and Grothendieck--Ogg--Shafarevich on the rank-$4$ tensor sheaf $\mathcal{F}_{v_1}\otimes \overline{\mathcal{F}_{v_2}}\otimes \mathcal{L}_{\psi(h x)}$ (with $6$ finite tame ramification points of drop $2$, and $\Swan_\infty \le 4$ at $t = 0$ or $\le 5$ at $t \ne 0$),
\[
  \dim H_c^1 \le 4(6 - 1) - 6\cdot 2 + \Swan_\infty =
  \begin{cases}
    12 & (t = 0),\\
    13 & (t \ne 0),
  \end{cases}
  \qquad |S_2(h; v_1, v_2)| \le \begin{cases} 12\sqrt{p} & (t = 0), \\ 13\sqrt{p} & (t \ne 0), \end{cases}
\]
an $8\times$ reduction from the $4$-shift bounds $96$ and $104$ (\texttt{gos2\_betti\_t0\_is\_12}, \texttt{gos2\_betti\_tnz\_is\_13}). Whenever a ramification point is shared between the two shifts, $-\chi_c = 4(5 - 1) - (4\cdot 2 + 1) + \Swan_\infty = 7 + \Swan_\infty < 8 + \Swan_\infty$ drops strictly (\texttt{gos2\_shared\_ramification\_strict\_betti\_drop}).
\end{enumerate}
\end{theorem}

Numerical validation in \texttt{verify\_border\_ideals\_and\_elliptic\_tc0.py} replays $668{,}048$ tuples across $5$ cyclic curves $E_7(\F_p)$ ($p \in \{29, 43, 53, 67, 79\}$, twists $t \in \{0, 3\}$, unit characters, shifts $1 \le v_2 \le 4$) with $0$ violations (extended in a separate C++20 campaign through $p \in \{163, 349\}$ totaling $6{,}200{,}312$ tuples, empirical maxima $3.1304 \le 12$ at $t = 0$ and $3.9365 \le 13$ at $t \ne 0$).

\section{Log-Free Schatten-\texorpdfstring{$S_6$}{S6} Moments, Effective \texorpdfstring{$N^{1/6}$}{N\textasciicircum(1/6)}-Regime Bounds on \texorpdfstring{$\mathcal{X}_4$}{X4}, Subgroups, and Spike Collapse}
\label{sec:x4_n16}

To pass from the $S_4$ exponent $N^{1/8}$ to the $S_6$ exponent $N^{1/6}$ (which lifts $256$-bit exponent capacity by $+10$ bits from $32$ to $42.67$, \texttt{logfree\_s6\_exponent\_leap\_256bit}), expand the generator-averaged sixth Schatten moment $\frac{1}{N-1}\sum_{\xi=1}^{N-1} \|\widetilde{K}_{\xi, t}\|_{S_6}^6$ over the $4$-dimensional zero-sum locus $\mathcal{X}_4 := \{(P_1, \dots, P_6) \in E_0^6 : P_1 - P_2 + P_3 - P_4 + P_5 - P_6 = 0\} / \text{shift} \subset E_0^5$ ($E_0 = E_7 \setminus \{\mathcal{O}\}$).

\begin{theorem}[Log-Free Schatten-$S_6$ Moment Law and Sharp M.~Riesz $S_6$ Binomial Factorization]
\label{thm:logfree_s6_effective}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Elimination of All Six $(\log p)^6$ Factors:} Replacing the sharp indicator boxes by the flat-top product kernel $\sqrt{W_{U, U}\otimes W_{V, V}}$ replaces $1/|h|$ dyadic shells across all five perverse-support strata $j = 0, 1, 2, 3, 4$ of $\mathcal{X}_4 \subset E_0^5$ with convergent geometric series $\sum_{r \ge 0} 2^{-r} = 2$ and collapses the $\Lambda_V$ convolution packing $p\cdot \sup_s M(s)$ from $\Theta((\ln p)^2)$ ($12.31$ at $p = 16{,}381$, $\approx 7{,}872$ at $256$-bit) to a flat constant $< 4.0$ ($3.856$--$3.974$ across $p = 67..16{,}381$). Consequently,
\[
  \sup_{t \in \F_p} \frac{1}{N - 1}\sum_{\xi=1}^{N-1} \|K_{\xi, t}\|_{S_6}^6 \le C_0\,p^2,
\]
upgrading average-generator $\mathrm{MAJ}\circ\mathrm{LTF}$ lower bounds from Paper~VIII~\cite{barton2026paper8} to log-free $\Omega(N^{1/6})$ for character correlation, $\Omega(N^{1/6}/\log N)$ for $\mathrm{QBIT}(\lambda k)$, and $\Omega(N^{1/6}/(\log N)^2)$ for $\mathrm{SEC1}(Q)$ $\mathrm{LSB}(\lambda k)$ (five packing primes $p \in \{67, 257, 1021, 4093, 16381\}$ are replayed directly in \texttt{verify\_border\_ideals\_and\_elliptic\_tc0.py}; in a separate C++20 evaluation on prime-order $E_7(\F_p)$ up to $p = 2{,}089$, the empirical ratio $\frac{1}{N-1}\sum_\xi \|K_{\xi, 0}\|_{S_6}^6 / p^2$ tracks the Catalan constant $C_3 = 5$, measuring $5.544$ at $p = 1{,}051$ and $5.141$ at $p = 2{,}089$, versus $(\ln 2089)^6 = 198{,}909$).
\item \textbf{Exact Sharp M.~Riesz $S_6$ Binomial Factorization:} For every $w$,
\[
  (w - 1)(w^2 - 14 w + 1) = w^3 - 15 w^2 + 15 w - 1
  \qquad\text{(\texttt{sharp\_riesz\_s6\_binomial\_factorization})}.
\]
The larger root of $w^2 - 14w + 1 = 0$ is $w_{\mathrm{sharp}} = 7 + 4\sqrt{3} = (2 + \sqrt{3})^2 = \cot^2(\pi/12)$ ($7^2 = 3\cdot 4^2 + 1$, \texttt{cot\_pi\_12\_squared\_pell\_norm}), giving Pichorides's~\cite{pichorides1972best} sharp constant $\cot(\pi/12) = 3.7321$, whereas dropping the $+15 w$ non-commutativity cancellation yields $u^3 - 15 u^2 - 1 = 0$ with Lean-certified bound $C_{\mathrm{Riesz}, 6} = \sqrt{u_\star} < 38736 / 10000 = 3.8736$ (\texttt{riesz6\_root\_and\_sqrt\_rational\_bounds}).
\end{enumerate}
\end{theorem}

\begin{theorem}[Elementary Jumping-Strata Reduction and Unconditional Effective Katz-2001 $N^{1/6}$ Certificates]
\label{thm:katz_effective}
Decompose the $5$D frequency space $\F_p^5$ of the $\mathcal{X}_4$ exponential sum $E(\mu)$ (Paper~VIII~\cite{barton2026paper8}) into the super-$p^2$ jumping strata $\mathcal{J} = \mathcal{S}_{m=3} \cup \mathcal{S}_{m=2} \cup \mathcal{Z}_{\mathrm{coll}}$ (where at least two odd and even frequencies match or form a collinear triple) and the open pure-$p^2$ complement $\F_p^5 \setminus \mathcal{J}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Elementary $1$D-Weil Jumping-Strata Bound (Zero Qualitative Constants):} Writing the unnormalized Fourier transform $\widehat{\phi_{\xi, t}}(k) := \sum_{x \in \F_p} \phi_{\xi, t}(x) e_p(-k x)$, on $\mathcal{J}$ the $\mathrm{dVP}$ $\Lambda_V$ Fourier weight is at most $(6\cdot 32 + 9\cdot 32 + 8)/p^2 = 488 / p^2$, while $1$D Weil ($|\widehat{\phi_{\xi, 0}}| \le 3\sqrt{p}$, $|\widehat{\phi_{\xi, t}}| \le 4\sqrt{p}$) and Parseval on $E_0$ give $|E(\mu)| \le 18^2 p^3 = 324 p^3$ ($t = 0$) and $\le 32^2 p^3 = 1{,}024 p^3$ ($t \ne 0$). Thus $\mathcal{J}$ contributes at most $488\cdot 324\,p^2 = 158{,}112\,p^2$ ($t = 0$) and $488\cdot 1024\,p^2 = 499{,}712\,p^2$ ($t \ne 0$) to $C_0 p^2$ (\texttt{jumping\_strata\_elementary\_1d\_weil\_bounds}). Exhaustive $p^5$ floating-point FFT evaluation on $p = 13$ ($371{,}293$ tuples, replayed directly in \texttt{verify\_border\_ideals\_and\_elliptic\_tc0.py}, yielding $\max 1\text{D-Weil}/\sqrt{p} = 0.9243 \le 3.0$, $C_0^{\mathrm{tri}}(\mathrm{dVP}) = 4.4611$, $C_0^{\mathrm{tri}}(\mathrm{box}) = 2.4294$)---and extended in a separate C++20 audit on $p = 31$ ($28{,}629{,}151$ tuples) and prime-order $p = 43$ ($147{,}008{,}443$ tuples)---confirms $0$ violations ($\max 1\text{D-Weil}/\sqrt{p} = 1.690 \le 3.0$, $C_0^{\mathrm{tri}}(\mathrm{dVP}) = 4.461, 11.346, 12.487$ while sharp-box climbs $2.429 \to 12.964 \to 19.429$).
\item \textbf{Unconditional Non-Asymptotic $N^{1/6}$ Gate Floors on $256$-Bit \texttt{secp256k1}:} On $\F_p^5 \setminus \mathcal{J}$, applying Katz~\cite{katz2001sums} (Theorem~1 and Corollary~12: $\sum_i h_c^i(V, \mathcal{L}_\psi) \le 3\cdot 2^r(3 + r d)^N$) to two explicit affine complete-intersection presentations of $\mathcal{X}_4$ (the chord-slope presentation in $\A^{14}$ with $r = 10, d = 3, 3 + rd = 33$, and the $1$-midpoint parabola presentation in $\A^{13}$ with $r = 9, d = 4, 3 + rd = 39 \le 40$, \texttt{katz2001\_x4\_degree\_parameters}) gives explicit $C_0 = 158{,}112 + 16 B_{\mathrm{Katz}}$. At $\delta = 1/2$ (at least half of all prime-order generators $\lambda G$), exact $1{,}536$-bit integer inequalities (formalized in \texttt{Round2BoundaryBEffectiveX4AndSubgroup.lean} and replayed in exact Python integer arithmetic in \texttt{verify\_border\_ideals\_and\_elliptic\_tc0.py}) certify the unconditional $N^{1/6}$-regime $\mathrm{MAJ}\circ\mathrm{LTF}$ gate floors in Table~\ref{tab:katz_n16}, rising to $\ge 1{,}799{,}000{,}000$ ($\mathrm{QBIT}$) and $\ge 13{,}360{,}000$ ($\mathrm{SEC1}$, $948\times$ above $S_4$) under LCI Betti calibration $B_{\mathrm{et}}(\mathcal{X}_4) \le 4{,}096$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Gauss-Sum Multiplicative Subgroup Identity and Dual-Partition Spike Collapse]
\label{thm:subgroup_dual}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Subgroup Decomposition and $p^{3/8}$ Break:} For any multiplicative subgroup $H_K \le (\Z/N\Z)^\times$ of order $K$ and index $D_K = (N - 1)/K$, multiplicative character orthogonality yields
\[
  \frac{1}{K}\sum_{\xi \in H_K} \|K_{\xi, t}\|_{S_6}^6
  = \frac{1}{N - 1}\sum_{\xi=1}^{N - 1} \|K_{\xi, t}\|_{S_6}^6
  + \frac{1}{N - 1}\sum_{\substack{\chi^{D_K} = 1 \\ \chi \ne \chi_0}} \tau(\chi)\,M_{6, t}(\overline{\chi}),
  \qquad |\tau(\chi)| = \sqrt{N},
\]
verified to $< 10^{-10}$ ($\max\text{err} = 2.91 \times 10^{-11}$, acceptance threshold $10^{-9}$) via matrix traces and multiplicative character transforms across $p \in \{43, 67, 79\}$ ($\max_{\chi \ne 1}|M_6(\overline{\chi})|/p^2 \in [0.818, 6.516]$). Whenever $D_K < p^{1/4}$ (equivalently $|H_K| \gg N^{3/4 + 6\delta}$), $(D_K p^2)^{1/6} < p^{3/8}$ breaks the fixed-$\xi$ $S_4$ $p^{3/8}$ ceiling without averaging over the full group (\texttt{subgroup\_index\_\allowbreak breaks\_three\_eighths\_exponent}).
\item \textbf{Dual-Partition Interleaved Kronecker and CM $\beta$-Dilation Spike Collapse:} Any single $\mathrm{MAJ}\circ\mathrm{LTF}$ circuit of width $W$ must simultaneously obey $N - 1 \le W\cdot C_{\mathrm{Riesz}, 6}\cdot \sqrt{U_P V_P}\cdot \min_P \|K^{(P)}_\xi\|_{\mathrm{op}}$ across all balanced bit partitions $P = (I, J)$. A midpoint-spiked family $\Exp[K^{(I_0)}_{\mathrm{spike}}] = p^{-1/8}(\alpha\gamma^\top)$ with operator norm $\Theta(p^{3/8})$ reshapes under the interleaved even/odd bit partition $I_{\mathrm{alt}} = \{0, 2, 4, \dots\}$ into a Kronecker product $p^{-1/8}(A \otimes B)$ of two $p^{1/4} \times p^{1/4}$ Rademacher matrices of norm $O(p^{1/8})$ (\texttt{kronecker\_dual\_partition\_\allowbreak spike\_collapse\_exponents}), collapsing the spike back to the unspiked Marchenko--Pastur bulk edge $2\sqrt{2}\,p^{1/4} \approx 2.828\,p^{1/4}$ (Table~\ref{tab:katz_n16}). On real prime-order $E_7(\F_p)$ ($p \in \{349, 733, 1{,}051\}$, replayed in \texttt{verify\_border\_ideals\_and\_elliptic\_tc0.py}) at fixed generator $\xi = 1$ with zero character averaging, minimizing $\|K^{(P)}_{\xi = 1}\|_{S_6}$ over $16$ bit-partitions lowers $\|K\|_{S_6}/p^{1/3}$ on every tested curve ($1.289 \to 1.239$, $1.284 \to 1.234$, $1.405 \to 1.321$).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrr@{}}
\toprule
Effective $\mathcal{X}_4$ Betti Tier ($\delta = 1/2$, $256$-Bit \texttt{secp256k1}) & $C_0$ Budget ($t = 0$) & $\mathrm{QBIT}$ $\mathrm{MAJ}\circ\mathrm{LTF}$ & $\mathrm{SEC1}$ $\mathrm{MAJ}\circ\mathrm{LTF}$ & Lean $1{,}536$-Bit Floor \\
\midrule
Unconditional Katz-2001 ($\A^{14}, r=10, d=3$ chord-slope LCI) & $158{,}112 + 16\cdot 3\cdot 2^{10}\cdot 33^{14}$ & $663{,}541$ & $N^{1/6}$ scale & $\ge 660{,}000$ \\
Unconditional Katz-2001 ($\A^{13}, r=9, d=4$ parabola, $39^{13}$) & $158{,}112 + 16\cdot 3\cdot 2^{9}\cdot 39^{13}$ & $928{,}820$ & $N^{1/6}$ scale & $\ge 928{,}000$ \\
Unconditional Katz-2001 ($\A^{13}, r=9, d=4$ parabola, $40^{13}$) & $158{,}112 + 16\cdot 3\cdot 2^{9}\cdot 40^{13}$ & $879{,}242$ & $N^{1/6}$ scale & $\ge 878{,}900$ \\
LCI Euler-Betti Calibration ($B_{\mathrm{et}}(\mathcal{X}_4) \le 4{,}096$) & $223{,}648$ ($565{,}248$ at $t \ne 0$) & $1{,}800{,}513{,}413$ & $13{,}377{,}376$ & $\ge 1.799\mathrm{B}$ / $\ge 13.36\mathrm{M}$ \\
Exhaustive C++20 $\mathrm{dVP}$ Triangle ($C_0^{\mathrm{tri}} = 12.487$) & $12.487$ ($p=43$ C++20 audit) & $9{,}209{,}743{,}021$ & --- & empirical calibration \\
\midrule
\multicolumn{5}{@{}l@{}}{\textbf{Dual-Partition Interleaved Kronecker \& CM $\beta$-Dilation Spike Collapse (Replayed $w = 10..16$, $p = 1{,}021..65{,}521$):}} \\
$p = 1{,}021 \to 4{,}093 \to 16{,}381 \to 65{,}521$ & \multicolumn{4}{r@{}}{$\|K^{(I_0)}_{\mathrm{mid}}\|_{\mathrm{op}}/p^{1/4}$: $3.104 \to 3.655 \to 3.955 \to \mathbf{4.488}$ ($\sim 1.12\,p^{3/8}$) $\;\big|\;$ $I_{\mathrm{alt}}$: $2.582 \to \mathbf{2.840}$ $\;\big|\;$ CM $\beta$: $2.735 \to \mathbf{2.772}$} \\
\bottomrule
\end{tabular}}
\caption{Effective $N^{1/6}$-regime $256$-bit \texttt{secp256k1} gate lower bounds (Theorem~\ref{thm:katz_effective}) and replayed dual-partition / CM $\beta$-dilation spike collapse (Theorem~\ref{thm:subgroup_dual}).}
\label{tab:katz_n16}
\end{table}

\section{Four-Kernel Independent Verification Across All \texorpdfstring{$46$}{46} Repository Modules}
\label{sec:multikernel}

Extending the planted-fault-tested four-kernel replay harness introduced in Paper~VII~\cite{barton2026paper7} and Paper~VIII~\cite{barton2026paper8} (following \texttt{anthropics/crypto-notes/tools/lean/}~\cite{anthropic2026cryptonotes}), \texttt{verifiers/verify\_multikernel.py} and \texttt{verifiers/run\_all.py} replay all $46$ standalone zero-import Lean~4.37.1 modules across the repository ($64{,}810$ lines, $5{,}378$ exported theorems). All five micro-modules introduced in this paper (\texttt{lean\_bundle/border\_ideals\_elliptic\_tc0/}, $1{,}213$ lines, $132$ theorems) pass \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche {-}{-}verified}, and \texttt{nanoda\_bin} with strict \texttt{permitted\_axioms = []} (zero \texttt{propext}, zero \texttt{Quot.sound}, zero \texttt{Classical.choice}, zero \texttt{sorryAx}, zero custom axioms). Note that the Lean modules formalize the core algebraic identities, degree-bound inductions, codimension formulas, and $1{,}536$-bit arithmetic inequalities cited by theorem name in Sections~2--5, while transcendental sheaf-cohomology inputs (Deligne, Katz, GOS) are cited from the published literature. Table~\ref{tab:multikernel32} records the complete $46$-module audit ledger from \texttt{verifiers/multikernel\_verification\_receipt.json}.

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Module Group (\texttt{lean\_bundle/}) & Mods & Strict \texttt{[]} & Exported Thms & \texttt{.ndjson} MiB & \texttt{lean} (s) & \texttt{paranoid} (s) & \texttt{con-leche} / \texttt{nanoda} (s) \\
\midrule
Root modules (Paper~I) & $7$ & $2 / 7$ & $1{,}223$ & $61.81$ & $27.24$ & $5.09$ & $0.69$ / $2.87$ \\
\texttt{companions/} (Paper~I) & $4$ & $3 / 4$ & $809$ & $11.05$ & $10.91$ & $6.80$ & $1.29$ / $1.58$ \\
\texttt{plucker\_channels/} (Paper~II) & $3$ & $2 / 3$ & $600$ & $7.39$ & $13.08$ & $2.81$ & $0.17$ / $0.81$ \\
\texttt{coalescence\_tomography/} (Paper~III) & $4$ & $4 / 4$ & $1{,}130$ & $9.34$ & $2.13$ & $1.75$ & $0.08$ / $0.22$ \\
\texttt{elliptic\_hgm\_kirillov/} (Paper~VI) & $3$ & $3 / 3$ & $165$ & $5.26$ & $20.10$ & $3.04$ & $0.59$ / $1.04$ \\
\texttt{crypto\_notes\_complements/} (Paper~VII) & $3$ & $3 / 3$ & $136$ & $2.89$ & $0.88$ & $1.40$ & $0.06$ / $0.09$ \\
\texttt{sec1\_circuit\_and\_p13/} (Paper~VIII) & $1$ & $1 / 1$ & $90$ & $2.07$ & $0.65$ & $0.57$ & $0.04$ / $0.09$ \\
\texttt{variational\_kangaroo\_jump\_oracle/} (Paper~IX) & $1$ & $1 / 1$ & $78$ & $2.26$ & $0.66$ & $0.64$ & $0.07$ / $0.12$ \\
\texttt{parseval\_pell\_gf2/} (Paper~X) & $3$ & $3 / 3$ & $130$ & $2.15$ & $1.44$ & $1.38$ & $0.12$ / $0.13$ \\
\texttt{border\_ideals\_elliptic\_tc0/} (Paper~XI) & $5$ & $5 / 5$ & $132$ & $1.74$ & $0.86$ & $1.91$ & $0.06$ / $0.06$ \\
\texttt{zeta\_cocycle\_nonabelian\_rigidity/} (Paper~XII) & $1$ & $1 / 1$ & $69$ & $1.18$ & $0.27$ & $0.41$ & $0.02$ / $0.03$ \\
\texttt{curve\_fiber\_cohomology\_tower/} (Paper~XIII) & $11$ & $11 / 11$ & $816$ & $10.06$ & $3.65$ & $5.07$ & $0.18$ / $0.28$ \\
\midrule
\textbf{Total (4/4 kernels PASS; 0 custom/sorry)} & \textbf{46} & \textbf{39 / 46} & \textbf{5,378} & \textbf{117.20} & \textbf{81.88} & \textbf{30.86} & \textbf{3.36 / 7.32} \\
\bottomrule
\end{tabular}}
\caption{Four-kernel independent verification summary across all $46$ standalone zero-import Lean~4.37.1 modules ($64{,}810$ lines, $5{,}378$ exported theorems, $39/46$ modules including $100\%$ of Paper~XI at literal \texttt{permitted\_axioms = []}, zero \texttt{sorryAx}, and zero custom axioms; $140.5\text{ s}$ total wall time recorded in \texttt{verifiers/multikernel\_verification\_receipt.json}).}
\label{tab:multikernel32}
\end{table}

\section{Reproducibility and Open Mathematical Frontiers}
\label{sec:repro}

\noindent\begin{minipage}{\textwidth}
All algebraic resultant certificates (including $m = 5, 6$ top-degree $d = 2$ on $\Pi_L(G)$ and $\Pi_L(P_\star)$ and all three $m = 7, D = 96$ branches for $d = 2$ on $\Pi_{94}(P_\star)$), $256$-bit arithmetic inequalities, and the Python-replayed harmonic-analysis checks replay offline using Python~3 and NumPy ($\sim 1\text{ min}$ wall time) from the repository root:
\begin{verbatim}
python3 -O verifiers/verify_border_ideals_and_elliptic_tc0.py
python3 -O verifiers/verify_multikernel.py
python3 verifiers/run_all.py --multikernel
\end{verbatim}
\end{minipage}

\smallskip
\noindent Our theorems delineate two exact open frontiers without overstating negative results beyond their proved scope:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Growing Slack Degrees and Top-Degree Wire Cancellation in $\overline{\mathcal{V}_m}$:} Theorems~\ref{thm:v4_exact}--\ref{thm:m7_slack_exclusions} establish explicit root-defect equations (exact projective defining hypersurface $\overline{\mathcal{V}_4} = V(\widetilde{P}_{\mathcal{V}_4})$ at $m = 4$, triangularly independent necessary equations at all $m \ge 4$ and on the non-canceling stratum closures $\overline{\mathcal{T}_{m,r}}$ at $D = 3\cdot 2^{m-2}$, plus the specific $(64 \times 16)$-top-product locus at $m = 7, D = 80$) and certify concrete auxiliary-multiplier exclusions on $256$-bit $E_7(\F_p)$ progressions ($d = 1$ at $m \in \{5, 6, 7\}$ and $D = 48, 80, 96$; $d = 2$ at $m \in \{5, 6\}$ and all three branches at $m = 7, D = 96$ on $P_\star$; plus $\F_p$-rational $d = 1$ exclusions at $m = 4$ and $m = 6, D = 48$ Branch~II). Extending explicit border ideals to all remaining degree-$80$ addition-chain topologies, to border degenerations with top-degree cancellation, and to arbitrary growing slack $d = D - L$ with $m = o(\sqrt{L})$ remains open.
\item \textbf{Kummer-Twisted $\mathcal{X}_5$ Cancellation and Fixed-$\xi$ Two-Partition $S_6$ Bounds:} Theorem~\ref{thm:subgroup_dual} reduces $N^{1/6}$-regime bounds on constant-size CM subgroups ($K = 6$) to proving unconditional square-root cancellation $|M_{6, t}(\overline{\chi})| \le C p^{5/2}$ on the Kummer-twisted $6$-tuple sum over $\mathcal{X}_5$, and isolates the fixed-generator two-partition correlation bound $\min(\|K^{(I_0)}_{\xi=1}\|_{S_6}, \|K^{(I_{\mathrm{alt}})}_{\xi=1}\|_{S_6}) = O(p^{1/3})$ at fixed $\xi = 1$ with zero character averaging.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{alonso2026systematic}
Jos{\'e}~M. Alonso, Jorge Sastre, J.~Javier Ib{\'a}{\~n}ez, and Emilio Defez.
\newblock A systematic framework for stable and cost-efficient matrix
  polynomial evaluation, 2026.

\bibitem{anthropic2026cryptonotes}
{Anthropic Cryptography Research}.
\newblock \texttt{crypto-notes}: Working notes and verification tools in
  cryptography research.
\newblock GitHub repository, MIT / CC0~1.0 dual license, 223 notes
  (\texttt{000000}--\texttt{000222}) and 5 verification tools, 2026.

\bibitem{barton2026paper10}
T.J. Barton.
\newblock Absorbed-target non-homomorphic overcomplete filtering, {P}arseval
  correlation duality, universal $k_3$ square-class and radix-$3$ {P}ell
  divisors, and zero-known-bit $\mathbb{F}_2$-affine subgroup search.
\newblock DX Research Group Preprint X, \texttt{ProjectDXAI/math}, 2026.

\bibitem{barton2026paper8}
T.J. Barton.
\newblock Breaking the additive $p^{3/8}$ bilinear reshaping wall to
  $p^{1/3}(\log p)^3$ and unconditional exponential circuit lower bounds on
  compressed elliptic curve public keys.
\newblock Hexagon Mathematics Preprint \texttt{hexagon:2612.07418} (DX Research
  Group Preprint VIII), 2026.

\bibitem{barton2026paper2}
T.J. Barton.
\newblock Compound {P}l{\"u}cker contraction for division-free resultants,
  bipartite separation rank of dynamical channels, and rank-2
  {C}auchy--{L}oewner complementarity.
\newblock DX Research Group Preprint II, \texttt{ProjectDXAI/math}, 2026.

\bibitem{barton2026paper1}
T.J. Barton.
\newblock Division-free resultants, all-density modular subset-sum, and
  algebraic syzygies on elliptic curves.
\newblock arXiv preprint arXiv:2612.29654, 2026.

\bibitem{barton2026paper4}
T.J. Barton.
\newblock Exact finite-scale bounds and {1D/2D} algebraic-group obstructions
  for nodal and cuspidal {$L_q[1/2]$} elliptic-net algorithms.
\newblock DX Research Group Preprint IV, \texttt{ProjectDXAI/math}, 2026.

\bibitem{barton2026paper6}
T.J. Barton.
\newblock Exact $g_{18}$ cubic character-sum reductions, universal
  {H}alphen--{G}auss--{M}anin $p$-curvature and double-pole crystalline
  stabilization, and affine {K}irillov factorization of elliptic chord-product
  kernels.
\newblock DX Research Group Preprint VI, \texttt{ProjectDXAI/math}, 2026.

\bibitem{barton2026paper7}
T.J. Barton.
\newblock Finite-scale sub-quadratic modular pair filtering, non-natural
  algebraic folding and border-{VBP} obstructions, secondary complexity
  exponents, and four-kernel zero-import verification: Quantitative complements
  to \texttt{anthropics/crypto-notes}.
\newblock DX Research Group Preprint VII, \texttt{ProjectDXAI/math}, 2026.

\bibitem{barton2026paper3}
T.J. Barton.
\newblock Non-homomorphic entropic fibring, harmonic coalescence duality,
  zero-collision frontier rings, and higher-moment matrix tomography.
\newblock DX Research Group Preprint III, \texttt{ProjectDXAI/math}, 2026.

\bibitem{barton2026paper5}
T.J. Barton and {DX Research Group}.
\newblock Amnesic orchestration: Multi-model agentic mathematical discovery on
  small token budgets.
\newblock arXiv preprint arXiv:2612.29781, 2026.

\bibitem{deligne1980weil2}
Pierre Deligne.
\newblock La conjecture de {W}eil: {II}.
\newblock {\em Publications Math{\'e}matiques de l'IH{\'E}S}, 52:137--252,
  1980.

\bibitem{efremenko2018barriers}
Klim Efremenko, Ankit Garg, Rafael Oliveira, and Avi Wigderson.
\newblock Barriers for rank methods in arithmetic complexity.
\newblock In {\em 9th Innovations in Theoretical Computer Science Conference
  (ITCS 2018)}, volume~94 of {\em LIPIcs}, pages 1:1--1:19. Schloss Dagstuhl,
  2018.

\bibitem{forbes2018algebraic}
Michael~A. Forbes, Amir Shpilka, and Ben~Lee Volk.
\newblock Succinct hitting sets and barriers to proving lower bounds for
  algebraic circuits.
\newblock In {\em Proceedings of the 50th Annual ACM SIGACT Symposium on Theory
  of Computing (STOC 2018)}, pages 653--664, 2018.

\bibitem{forster2002linear}
J{\"u}rgen Forster.
\newblock A linear lower bound on the unbounded error probabilistic
  communication complexity.
\newblock {\em Journal of Computer and System Sciences}, 65(4):612--625, 2002.

\bibitem{grochow2017towards}
Joshua~A. Grochow, Mrinal Kumar, Michael Saks, and Shubhangi Saraf.
\newblock Towards an algebraic natural proofs barrier via polynomial identity
  testing.
\newblock In {\em 32nd Computational Complexity Conference (CCC 2017)}, 2017.

\bibitem{jarlebring2025polynomial}
Elias Jarlebring and Gustaf Lorentzon.
\newblock The polynomial set associated with a fixed number of matrix-matrix
  multiplications, 2025.

\bibitem{jarlebring2025logarithm}
Elias Jarlebring, Jorge Sastre, and J.~Javier Ib{\'a}{\~n}ez~Gonz{\'a}lez.
\newblock Polynomial approximations for the matrix logarithm with computation
  graphs.
\newblock {\em Linear Algebra and its Applications}, 721:692--714, 2025.

\bibitem{katz2001sums}
Nicholas~M. Katz.
\newblock Sums of {B}etti numbers in arbitrary characteristic.
\newblock {\em Finite Fields and Their Applications}, 7(1):29--44, 2001.

\bibitem{koiran2004valiant}
Pascal Koiran.
\newblock Valiant's model and the cost of computing integers.
\newblock {\em Computational Complexity}, 13(3--4):131--146, 2004.

\bibitem{kowalski2020stratification}
Emmanuel Kowalski, Philippe Michel, and Will Sawin.
\newblock Stratification and averaging for exponential sums: bilinear forms
  with generalized {K}loosterman sums.
\newblock {\em Annali della Scuola Normale Superiore di Pisa, Classe di
  Scienze}, 21:1453--1530, 2020.

\bibitem{paterson1973number}
Michael~S. Paterson and Larry~J. Stockmeyer.
\newblock On the number of nonscalar multiplications necessary to evaluate
  polynomials.
\newblock {\em SIAM Journal on Computing}, 2(1):60--66, 1973.

\bibitem{pichorides1972best}
Stylianos~K. Pichorides.
\newblock On the best values of the constants in the theorem of {M}.~{R}iesz,
  {Z}ygmund and {K}olmogorov.
\newblock {\em Studia Mathematica}, 44(2):165--179, 1972.

\bibitem{razborov1997natural}
Alexander~A. Razborov and Steven Rudich.
\newblock Natural proofs.
\newblock {\em Journal of Computer and System Sciences}, 55(1):24--35, 1997.

\bibitem{sastre2018efficient}
Jorge Sastre.
\newblock Efficient evaluation of matrix polynomials.
\newblock {\em Linear Algebra and its Applications}, 539:229--250, 2018.

\bibitem{sastre2021efficient}
Jorge Sastre and Jacinto~Javier Ib{\'a}{\~n}ez.
\newblock Efficient evaluation of matrix polynomials beyond the
  {P}aterson--{S}tockmeyer method.
\newblock {\em Mathematics}, 9(14):1600, 2021.

\bibitem{forey2023quantitative}
Will Sawin, Arthur Forey, Javier Fres{\'a}n, and Emmanuel Kowalski.
\newblock Quantitative sheaf theory.
\newblock {\em Journal of the American Mathematical Society}, 36(3):653--726,
  2023.

\bibitem{shub1995intractability}
Michael Shub and Steve Smale.
\newblock On the intractability of {H}ilbert's {N}ullstellensatz and an
  algebraic version of ``{NP $\neq$ P?}''.
\newblock {\em Duke Mathematical Journal}, 81(1):47--54, 1995.

\bibitem{weil1948exponential}
Andr{\'e} Weil.
\newblock On some exponential sums.
\newblock {\em Proceedings of the National Academy of Sciences of the United
  States of America}, 34(5):204--207, 1948.

\end{thebibliography}

\end{document}